\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{lmodern,amssymb}
\usepackage[width=150mm,height=238mm,hcentering,headsep=6mm,footskip=11mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{23,61,98}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,
  urlcolor=inkblue,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\newcommand{\ab}{\mathrm{ab}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\im}{im}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}

\DeclareMathOperator{\CH}{CH}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\parbox{.99\textwidth}{\centering\Large\bfseries \@title\par}\end{center}}
\renewcommand{\@setauthors}{\vskip5pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip7pt}
\makeatother

\title[Points on the generic Jacobian]
{Points on the generic Jacobian over abelian\\ extensions and extensions of small degree}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{2 January 2027}
\subjclass[2020]{Primary 14H40, 14G05. Secondary 14H10, 14C25, 11G10}
\keywords{Generic Jacobian, Franchetta conjecture, abelian extensions, Kummer variety, canonical divisors}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},
  pdftitle={Points on the generic Jacobian over abelian extensions and extensions of small degree}}
\begin{document}
\begin{abstract}
Let $J$ be the Jacobian of the generic curve of genus $g$ over
$K=\mathbf C(\mathcal M_g)$. We prove that $J(K^{\mathrm{ab}})=0$
for $g\ge5$. For $g=4$ this group is infinite cyclic, generated by
the difference of the two trigonal classes. This settles the
conjecture of Pirola and Farkas on the generic Kummer variety.
We determine the integral point group after adding any number of
free markings. For $g\ge5$ and at least one mark, the smallest
degree of an extension giving a new point is exactly $g-1$.
Without marks we prove that the least degree of a nonzero point
is asymptotic to $2g-2$, with an explicit error of order
$\sqrt g$. In particular this answers Ellenberg's question on
points of bounded degree. The proof combines a contact form for
abelian logarithms, two variations of the curve and a maximal
isotropic subbundle constructed from a canonical divisor.
\end{abstract}
\maketitle

\section{Introduction}
Let $C$ be the generic curve of genus $g\ge4$ over
$K=\C(\mathcal M_g)$ and let $J=\operatorname{Pic}^0_{C/K}$.
We work on the open set where the universal curve exists over the
coarse moduli space. Fix an algebraic closure $\overline K$ and
write $G_K=\Gal(\overline K/K)$. Denote by $K^{\ab}$ the union in
$\overline K$ of all finite abelian Galois extensions of $K$.
There is no condition on their ramification.

The strong Franchetta theorem gives
$\operatorname{Pic}_{C/K}(K)=\Z K_C$, where $K_C$ is the canonical
class \cite[Theorem~5.1]{Schroer}. In particular $J(K)=0$.
What is the first extension of $K$ on which a nonzero point occurs?
We study this question by restricting either the Galois group or
the degree of the extension.

\subsection{Abelian extensions}
In genus four the canonical curve lies on a unique smooth quadric.
The two rulings cut out trigonal classes $D_1,D_2$, with
$D_1+D_2=K_C$. Write $K_0$ for the quadratic extension separating
the two rulings and put $\gamma_P=D_1-D_2$. The $D_i$ are points of
$\operatorname{Pic}^3_{C/K}(K_0)$. We use divisor classes in the
Picard scheme throughout, so the rulings do not require a choice of
lines over $K_0$.

\begin{theorem}\label{thm:universal}
The full group of points is
\[
              J(K^{\ab})=
          \begin{cases}
           0 & (g\ge5),\\
           \Z\gamma_P & (g=4).
          \end{cases}
\]
In particular it is torsion free. In genus four it equals $J(K_0)$.
\end{theorem}

Xue \cite[Theorem~1.3]{Xue} proved the integral equality
$J(K_0)=\Z\gamma_P$. Voisin \cite[Theorem~1.7]{Vo26} classified
the rational sections of the genus four Kummer fibration,
allowing the quadratic extension to vary. In higher genus Pirola
and Farkas conjectured that the generic Kummer variety
$J/\{\pm1\}$ has only the zero $K$-point
\cite[Conjecture~1.8]{Vo26}. A geometric lift of a rational Kummer
point is defined over an extension of degree at most two, so
Theorem~\ref{thm:universal} proves the conjecture. We give the
argument for Kummer points first, in Proposition~\ref{prop:kummer}.

\subsection{Adding marked points}
Let $p_1,\ldots,p_n$ be independent generic points of $C$, with
$n\ge0$. Work over $F=\C(\mathcal M_{g,n})=K(C^n)$, using $F=K$
when $n=0$. We keep the letters $C,J$ for their base changes.
Take $\overline F$ containing $\overline K$ and put $N=2g-2$.

\begin{theorem}\label{thm:marked}
For $g\ge5$ one has
\[
 J(F^{\ab})=J(F)=
 \left\{\sum_{i=1}^n a_i p_i-bK_C\ \middle|\
                 a_i,b\in\Z,\quad \sum_i a_i=Nb\right\}.
\]
For $g=4$ one has
\[
 J(F^{\ab})=J(FK_0)=
 \left\{\sum_{i=1}^n a_i p_i-bD_1-cD_2\ \middle|\
                a_i,b,c\in\Z,\quad \sum_i a_i=3(b+c)\right\}.
\]
The indicated groups are free of ranks $n$ and $n+1$, respectively.
In genus four $J(F)$ is given by $b=c$. For $n\ge1$ the subgroup
$J(F)+\Z\gamma_P$ has index two in $J(F^{\ab})$.
\end{theorem}

The index can be seen in a single point. In genus four,
$2(3p_1-D_1)=6p_1-K_C-\gamma_P$, whereas $3p_1-D_1$ does not
belong to the sum of the two indicated subgroups.

\subsection{Extensions of small degree}
In 2013 Ellenberg \cite{Ellenberg} asked whether, for each fixed
degree bound, there are only finitely many genera for which a
nontorsion point on the generic Jacobian is defined over an
extension of bounded degree. The next theorem gives an affirmative
answer with explicit bounds. Define
\[
 d_{g,n}=\min\{[L:F]:L/F\text{ finite},\ J(L)\ne J(F)\},
 \qquad d_g=d_{g,0}.
\]

\begin{theorem}\label{thm:intro-degree}
For every $g\ge5$ and $n\ge1$ one has $d_{g,n}=g-1$.
Without markings one has
\begin{equation}\label{eq:main-degree}
      2g-1-\left\lceil\frac52\sqrt g-\frac34\right\rceil
                           \ \le\ d_g\ \le\ 2g-2 .
\end{equation}
In particular $d_g/(2g-2)\to1$. The lower bound is at least
$g-1$ for $g\ge5$ and at least $g$ for $g\ge7$. A nontorsion
point of degree $2g-2$ exists for every $g\ge5$.
In genus four $d_{4,n}=2$ for all $n\ge0$.
\end{theorem}

With a mark the differential having a zero of order $g-1$ at $p_1$
leaves $g-1$ residual zeros. We show that they form one orbit and
that the difference of any one of them with $p_1$ realizes the
minimum. Corollaries~\ref{cor:marked-degree} and~\ref{cor:marked-sharp}
prove the marked assertions, including stability over certain infinite
Galois extensions. The unmarked assertions for $g\ge5$ follow from
Theorems~\ref{thm:degree} and~\ref{thm:asymptotic}.
The genus four assertion follows from Theorem~\ref{thm:marked}.
We also obtain a statement about each canonical divisor over $K$.
For $g\ge7$ its $2g-2$ geometric points form a doubly transitive
Galois set (Corollary~\ref{cor:twotransitive}). Here the divisor
can be chosen arbitrarily among the effective canonical divisors
defined over $K$.

\subsection{Two geometric inputs}
Write $V=J(\overline K)\otimes_\Z\C$. The group $G_K$ acts on the
points and fixes the complex coefficients. Each vector has finite
orbit. The rank of a tensor is the dimension of the image of
contraction with the dual space.

\begin{theorem}\label{thm:exterior}
Every nonzero tensor in $(\bigwedge^2 V)^{G_K}$ has rank at least
$4g-6$. Every irreducible constituent of $V$ of dimension less than
$2g-3$ is of orthogonal type and has multiplicity one. Every
constituent of symplectic type has dimension at least $4g-6$.
\end{theorem}

Here the two types refer to the existence of a nondegenerate
invariant symmetric or alternating bilinear form. The theorem reduces
the abelian case to quadratic extensions. In the general case it
converts the problem into relations among symmetric tensors.
A second consequence of the same method concerns a single divisor.

\begin{theorem}\label{thm:square}
Let $C$ be a very general complex curve of genus $g\ge4$.
If $D\in\operatorname{Pic}^0(C)$ and
$D\boxtimes D=0$ in $\CH^2(C\times C)_\Q$, then $D$ is torsion.
On $J(C)$ and on $\Sym^2 C$ every class in $\operatorname{Pic}^0$
with square zero in the rational Chow ring is torsion.
\end{theorem}

The last assertion extends \cite[Theorem~1.2(ii)]{Vo26} from
genus four to all $g\ge4$, as proposed in \cite[Remark~1.4]{Vo26}.
The proof starts with a uniform independence statement for abelian
logarithms tested against canonical forms
(Corollary~\ref{cor:directions}). It follows from a contact form
and Gao's mixed Ax--Schanuel theorem. On the ordered square of the
universal curve we use the degree four cohomology theorem of
Canning, Larson and Payne \cite{CLP}. Two Schiffer variations give
an identity at each pair of zeros of a canonical form. Varying one
mark instead of one of these zeros controls the contribution of
the marked points. For the degree bounds we use the identities
simultaneously at all the zeros. We realize the resulting
alternating forms as the polar parts of one matrix. Its graph
defines a maximal isotropic subbundle on the generic curve.
The strong Franchetta theorem constrains the degrees in the
slope filtration of the dual bundle. A section bound of Feyzbakhsh
and Li and a deformation argument using Teixidor's canonical
Petri theorem then force a common line in a configuration of
planes. Section~\ref{sec:intermediate} rules out such a line.

\section{Abelian logarithms in canonical directions}\label{sec:contact}

We need to test several algebraic points of a Jacobian against the
same differential on the curve. We first give a dimension estimate
for the directions in which those tests become dependent. Two
ingredients enter the estimate. A contact form bounds the rank of a
map built from the logarithms. The mixed Ax--Schanuel theorem rules
out positive-dimensional fibers of that map when the periods vary.

\subsection{A dimension estimate in the Kuga family}
Let $S$ be a smooth irreducible complex variety of dimension $s$,
and let $A\to S$ be a principally polarized abelian scheme of relative
dimension $g$. Suppose that a very general fiber has Mumford--Tate
group $\operatorname{GSp}_{2g}$. Write $k=\C(S)$. We may pass to a
finite cover and shrink to a smooth open set to give the family a
full level structure of level at least three and to realize any
finite list of points in $A(\bar k)$ as sections. On a simply
connected analytic ball we choose a symplectic marking and write
\[
 A_x=\C^g/(\Z^g+\tau(x)\Z^g),\qquad \tau(x)\in\mathfrak H_g .
\]
Here $\mathfrak H_g$ is Siegel space. In the normalized frame let
$U=\C^g$ denote the space of invariant one-forms, so that a logarithm
takes values in $U^\vee$.

\begin{lemma}\label{lem:contact-ax}
Let $P_1,\ldots,P_\ell$ be points independent in
$A(\bar k)\otimes_{\Z}\Q$ and let $w_i$ be local logarithms.
At a very general point of the ball, let $B$ be an irreducible
analytic germ on which $\tau$ is nonconstant. If
$(\tau,w_1,\ldots,w_\ell)$ on $B$ satisfies algebraic conditions of
codimension at least $a$ in
$\Sym^2 U^\vee\times (U^\vee)^\ell$, then
\[
                         \dim B\le s-a .
\]
The conditions may be chosen after the base point of the germ.
\end{lemma}

\begin{proof}
Put $V=\Q^{2g}$ with its standard symplectic form,
$G=\operatorname{GSp}(V)$ and $h_g=g(g+1)/2$. The $\ell$-fold
fiber product of the universal abelian scheme over the chosen
connected Siegel variety is a Kuga variety $M$ with group
$P=V^\ell\rtimes G$. Its uniformization $u$ has domain
$\mathcal X=\mathfrak H_g\times(\C^g)^\ell$. These are algebraic
coordinates on a chart of Gao's ambient variety $\mathcal X^\vee$. The pure
coordinate is the graph of a Lagrangian, and the map
$(a',b')\mapsto a'+\tau b'$ identifies each quotient of $V_{\C}$
by that Lagrangian with $\C^g$
\cite[\S 2.5, Proposition~2.8 and Example~2.9]{GaoAS}.

Choose the base point where the pure Mumford--Tate group is $G$
and no nonzero integral combination of the $P_i$ is torsion.
The latter excludes countably many proper closed sets, by independence
at the generic point. We verify that the corresponding lift to
$\mathcal X$ lies in no proper mixed Shimura subdatum. Let $v$ be
its real Betti coordinate in $V(\mathbf R)^\ell$, and $h$ the pure
Hodge homomorphism. The mixed homomorphism is the conjugate of $h$
by $v$, given by
\[
                       t\longmapsto ((1-h(t))v,h(t)).
\]
Any rational algebraic subgroup $Q$ containing this homomorphism
projects onto $G$. Consequently $Q\cap V^\ell$ is a $G$-submodule
$V\otimes W$ for some $W\subset\Q^\ell$, by absolute irreducibility
of the standard representation. If $W$ is proper, choose a nonzero
integral row $e$ annihilating it. Under the map induced by $e$ to
$V\rtimes G$ the image of $Q$ projects isomorphically onto $G$,
so is the graph of a rational algebraic cocycle $b$. Comparing
$b((-1)q)$ and $b(q(-1))$ for the central scalar $-1$ gives
\[
                        b(q)=(1-q)b(-1)/2 .
\]
Since $h(-1)=-1$, this forces $e(v)=b(-1)/2\in V(\Q)$, contrary
to the choice of the base point. Thus $Q=P$.

By \cite[version~6, Theorem~8.1 and Corollary~8.3]{GaoWS},
bi-algebraic subvarieties are weakly special. In the description
of \cite[Definition~3.9]{GaoAS}, a weakly special domain through
our lift must therefore be an orbit of a normal subgroup of
$P^{\mathrm{der}}=V^\ell\rtimes\operatorname{Sp}(V)$.
If its pure projection is nonconstant, the connected subgroup maps
onto $\operatorname{Sp}(V)$ by simplicity of the symplectic Lie
algebra. Its commutators with $V^\ell$ generate $V^\ell$.
The orbit is then all of $\mathcal X$. This proves that the
bi-algebraic closure of the lifted germ is $\mathcal X$.

Let $r$ be the dimension of the image closure of the algebraic map
$S\to M$ defined by the family and the $\ell$ points. We may work
where this map has constant rank $r$. To apply the theorem to a
closed analytic set, intersect the given algebraic conditions in
$\mathcal X$ with the inverse image under $u$ of that image closure.
Take an irreducible component containing the lifted germ. Its dimension
is at least $\dim B-(s-r)$, since the local lifting map has fibers
of dimension $s-r$. The component has
nonconstant pure projection and hence the same full bi-algebraic
closure. Its Zariski closure in the uniformizing coordinates has
dimension at most $h_g+g\ell-a$, and that of its image under $u$ has
dimension at most $r$. Gao's weak Ax--Schanuel theorem
\cite[Theorem~3.5]{GaoAS} gives
\[
          r+h_g+g\ell-a\ \ge\ \dim B-(s-r)+h_g+g\ell .
\]
This proves the assertion even when the classifying map has
positive-dimensional fibers.
\end{proof}

\subsection{The contact form}
Take $m\ge1$ independent vectors in $A(\bar k)\otimes_{\Z}\C$.
Choose actual points $P_i$ as in Lemma~\ref{lem:contact-ax} whose
complex span contains them. Write $z_1,\ldots,z_m$ for the
corresponding constant complex linear combinations of the $w_i$.
For $\alpha\in U$ put
\[
       D_{x,\alpha}=\{\xi\in T_xS:d\tau_x(\xi)\alpha=0\}.
\]
The restrictions of $\alpha^t dz_j$ to $D_{x,\alpha}$ are independent
of the choices of logarithms. A change of logarithm adds a constant
plus $\tau$ times a constant vector. This also accounts for every
relation among the points modulo torsion, since a torsion section
has logarithm $a+\tau b$ for constant rational vectors $a,b$.

These restrictions have an algebraic interpretation. For an actual
section $P$ and a tangent vector $\xi\in D_{x,\alpha}$, push out the
cotangent sequence along $A_x$ by evaluation on $\xi$. The resulting
extension of $\Omega^1_{A_x}$ by $\OO_{A_x}$ admits a lift of
$\alpha$, since the connecting map is, up to sign, the derivative
of the Hodge filtration, represented by $d\tau_x(\xi)$ in period
coordinates. Evaluate the lift along $P$ and subtract its value along
the zero section, in direction $\xi$. The difference is independent
of the lift because functions on $A_x$ are constant. On the covering
space the form $\alpha^t dz$ itself descends in this direction, and
the difference is $\alpha^t dz_P(\xi)$. This construction is algebraic
in the parameters. Indeed the extensions are obtained by pushout on
the tangent bundle of the base, and on strata of constant cohomology
dimensions the lifts can be chosen locally by cohomology and base
change. This lets us use the rank conditions below also on the
geometric generic fiber.

\begin{theorem}\label{thm:contact}
For $x$ in the ball, consider the incidence of
$[\alpha]\in\PP U$, $[c]\in\PP^{m-1}$ and $b\in U$ satisfying
\begin{equation}\label{eq:contact-incidence}
        \alpha^t\left(\sum_{j=1}^m c_j dz_j-d\tau\,b\right)=0
                             \quad\text{in }T_x^*S .
\end{equation}
On each chart normalize one nonzero coordinate of $c$ to one,
scaling $b$ along with $c$. Suppose the moduli map is generically
finite onto its image. Then for general $x$ the dimension of this
incidence, including $b$, is at most $2g+m-2-s$. A negative bound
means that the incidence is empty.

The same bound holds if, on each local component of the total
incidence dominating an open set of the ball, every positive-dimensional
general fiber germ of the map \eqref{eq:contact-map} below has nonconstant
$\tau$. In particular it suffices that, over a dense open set, no
positive-dimensional germ in the base have $\tau$ and all the
$\alpha^t z_j$ constant for some fixed $0\ne\alpha\in U$.
\end{theorem}

\begin{proof}
The projection forgetting $b$ records a relation among the restrictions
to $D_{x,\alpha}$, since the annihilator of $D_{x,\alpha}$ is the
image of $b\mapsto\alpha^t d\tau\,b$. Work on the chart $c_1=1$.
Allow $x$ to vary and put
\[
             a=\sum_j c_j z_j-\tau b,\qquad
             Y=U^\vee\times U\times\C^{m-1}.
\]
On the incidence we have a map to $\PP(T^*Y)$ given by
\begin{equation}\label{eq:contact-map}
 \Phi=\big(a,b,c_2,\ldots,c_m\,\big|\,
      [\,\alpha,\tau\alpha,-\alpha^t z_2,\ldots,-\alpha^t z_m\,]\big).
\end{equation}
The contact form pulls back, in this local trivialization, to
\[
     \alpha^t da+(\tau\alpha)^t db-\sum_{j=2}^m\alpha^t z_j\,dc_j
          =\alpha^t\left(\sum_j c_j dz_j-d\tau\,b\right)=0 .
\]
Thus the rank of $\Phi$ on the smooth locus of any component is at
most $\dim Y-1=2g+m-2$. Indeed the exterior derivative of a local
contact form is symplectic on its kernel, and the tangent image is
isotropic there.

Take a component dominating an open set of the ball, of relative
dimension $e$. At a general smooth point over a very general base
point, a germ of a fiber of $\Phi$ has dimension at least
$s+e-2g-m+2$. Its projection to the ball preserves dimension since
$[\alpha],c,b$ are fixed. Normalize one coordinate of $\alpha$ to
one. The fiber then satisfies
\begin{equation}\label{eq:contact-level}
       \tau\alpha=\mathrm{const},\qquad
       \alpha^t z_j=\mathrm{const}\quad(2\le j\le m),\qquad
       \sum_j c_j z_j=a+\tau b .
\end{equation}
These also fix $\alpha^t z_1$ by symmetry of $\tau$. Hence either
generic finiteness or the last sufficient condition in the theorem
ensures that $\tau$ varies on every positive-dimensional general
fiber germ.

The conditions in \eqref{eq:contact-level} have codimension
$2g+m-1$ in the full coordinates $(\tau,w_1,\ldots,w_\ell)$.
The map $\tau\mapsto\tau\alpha$ on symmetric matrices is surjective,
the $z_j$ are independent row combinations, and the last vector
equation solves for $z_1$. Lemma~\ref{lem:contact-ax} bounds the
dimension of a positive-dimensional fiber germ by $s-2g-m+1$,
contradicting the lower bound. Hence $s+e\le 2g+m-2$.

This gives the asserted estimate on the general fiber. Indeed, on
finitely many affine charts the equations are polynomial in the
incidence variables, with holomorphic coefficients in $x$. Stratify
the affine space of coefficients by fiber dimension and pull back
to the ball. On a dense open the dimension is constant, and a
component of maximal fiber dimension there dominates a local open
set. The same argument applies on every chart.
\end{proof}

\subsection{The universal Jacobian with free markings}
Let $C$ now denote a fiber of the universal curve of genus $g\ge3$,
with $n\ge0$ distinct marked points $p_i$. In this setting we use
$S$ for the divisor $\sum_i p_i$ and put $U=H^0(C,K_C)$ and
$N=2g-2$. Work over a
generically finite cover of an open set of $\mathcal M_{g,n}$,
shrinking so that the map is \'etale. By Serre duality the cotangent
space is $H^0(C,2K_C+S)$. For a combination $P$ of points with
logarithm $z_P$
write
\[
             Q_P(\alpha)=\alpha^t dz_P\in H^0(C,2K_C+S).
\]
The image of $b\mapsto\alpha^t d\tau\,b$ is
$\alpha U\subset H^0(C,2K_C)$. Indeed the derivative of the period
map pairs a deformation with the product of the two differentials,
up to a fixed nonzero normalization. This follows by contracting
one differential with a cocycle in $H^1(C,T_C(-S))$ for the
deformation and pairing with the other by Serre duality.
In particular $b$ is unique in \eqref{eq:contact-incidence}.

For $D_\alpha=(\alpha)_0$, the class of $Q_P(\alpha)$ modulo
$\alpha U$ is equivalently its restriction to $D_\alpha+S$ as a
section of $2K_C+S$. Indeed the kernel of restriction is exactly
$\alpha U$. Multiplicities are added if a marked point is a zero
of $\alpha$.

\begin{corollary}\label{cor:directions}
For the unmarked universal Jacobian, take any fixed $m$ independent
vectors $P_j$ in $J(\bar K)\otimes_{\Z}\C$, with $K=\C(\mathcal M_g)$.
At a general base point the restrictions
\[
              Q_{P_j}(\alpha)|_{D_\alpha},\qquad 1\le j\le m ,
\]
have rank $\min(m,2g-3)$ for general $[\alpha]$. If $m\le g-2$,
they are independent for every nonzero $\alpha$, including those
with nonreduced zero divisor.

Over $F=\C(\mathcal M_{g,n})=K(C^n)$ take the $n$ points
$T_i=Np_i-K_C$ and $a$ further vectors in $J(\bar F)\otimes_{\Z}\C$
such that the entire list is independent. For this list the
incidence \eqref{eq:contact-incidence} has dimension at most $a-g+1$.
The restrictions to $D_\alpha+S$ are independent for general
$[\alpha]$ if $a\le2g-3$, and for every $[\alpha]$ if $a\le g-2$.
\end{corollary}

\begin{proof}
The generic Mumford--Tate group is the full group of symplectic
similitudes by the monodromy argument of
\cite[Remark~4.5, pp.~569--570]{MO}. The mapping class group acts
on integral homology through the full symplectic group. Level
structure retains a subgroup of finite index, and the free markings
do not change the generic pure Hodge structure.
For $n=0$ Torelli gives generic finiteness. With $s=3g-3$,
Theorem~\ref{thm:contact} gives $m-g+1$ as the dimension bound.
This is less than $\dim\PP U=g-1$ when $m\le2g-3$ and negative
when $m\le g-2$. For $m>2g-3$ take any $2g-3$ rows and use
$\dim\big(H^0(C,2K_C)/(\alpha U)\big)=2g-3$.

For the marked case, along a displacement $v$ of $p_j$ alone the
Abel integral gives
\[
              \alpha^t dz_{T_i}(v)=N\delta_{ij}\alpha_{p_j}(v).
\]
This proves independence of the $T_i$ by varying one marking at a
time. If $\tau$ is fixed, the unmarked curve is locally fixed by
Torelli. On such a fiber $\alpha^t z_{T_i}$ is $N$ times a local
primitive of $\alpha$ at $p_i$, up to a constant. This primitive has
discrete fibers even at a zero of $\alpha$. Constancy of all these
integrals fixes every marking locally. Thus the second hypothesis
of Theorem~\ref{thm:contact} holds. With $s=3g-3+n$ and $m=n+a$
we obtain the asserted bound. The empty list needs no argument.
\end{proof}

\section{Divisors on the ordered square of the universal curve}\label{sec:tests}

Let $M\subset\mathcal M_g$ be an open set of smooth curves with
trivial automorphism group, where $g\geq4$. We may shrink $M$.
Write $\cC\to M$ for the universal curve,
$X=\cC\times_M\cC$ for its ordered square, $\Delta$ for the diagonal
and $K_1,K_2$ for the two relative canonical classes on $X$.
For divisors $D,E$ we use $D\boxtimes E$ for the intersection of their
pullbacks from the first and second factors, respectively.

Take a map to $M$ from a pointed smooth analytic surface $(B,0)$ and
write $C$ for the central curve. We also use $C$ for the generic
curve when working over $K$. On $C^2$ we retain the differentials
of both parameters. More precisely, a codimension two cycle $Z$ on $X$
gives a class
\begin{equation}\label{eq:abs-class-univ}
 [Z]_{B,0}\in H^2(C^2,\Omega^2_{X_B}|_{C^2}),\qquad
 X_B=\cC_B\times_B\cC_B .
\end{equation}
Take its class in $H^2(X,\Omega_X^2)$, pull back to $X_B$ and
restrict the sheaf to $C^2$. We use the normalization of cycle
classes in which a divisor has the logarithmic Chern class.
All three operations allow complex coefficients.

\begin{lemma}\label{lem:taut-read}
For a cycle on $X$ there are constants $c,c'$ independent of $B$ and
the central point such that
\[
 [Z]_{B,0}=c[K_1K_2]_{B,0}+c'[\Delta K_1]_{B,0}.
\]
In particular an antisymmetric cycle has zero class in
\eqref{eq:abs-class-univ}.
\end{lemma}
\begin{proof}
The inverse image of $M$ in $\overline{\mathcal M}_{g,2}$ under
forgetting the two markings is $X$. At a collision one attaches a
rational component with three special points. This description also
follows by viewing the second forgetful map as the universal curve
over the space with one marking. Take the closure of $Z$ in this
compactification. By Canning, Larson and Payne
\cite[Theorem~1.5(1)]{CLP}, its degree four cohomology class is
tautological. The equality with a combination of tautological cycle
classes holds in $H^2(\Omega^2)$ by Hodge decomposition on the smooth
proper complex moduli stack. Here one can use the orbifold Hodge
decomposition, taking invariant forms in the finite quotient charts.
We can therefore restrict this equality as in
\eqref{eq:abs-class-univ}.

Recall the additive generators given by decorated stable graphs
\cite[Sections~2.1--2.2]{Pixon}. The graph without edges contributes
products of $\psi$ and $\kappa$ classes. On $X$
the cotangent classes are $K_i+\Delta$. Under forgetting the last
point the new $\kappa_a$ is the pullback of the old one plus
$\psi_{\rm last}^a$ \cite[Proposition~2.13]{Lian}.
The only boundary over $M$ is $\Delta$, with a rigid rational tail.
The decorations of degree one on the other component are generated
by the cotangent class at the node and classes pulled back from $M$.
On $X$ one has
\[
 \Delta^2=-\Delta K_1,\qquad \Delta K_1=\Delta K_2,
\]
by the normal bundle of the diagonal. Factors of positive codimension
from $M$ disappear in \eqref{eq:abs-class-univ}, since restriction of
their sheaf cohomology factors through a point. Similarly $K_i^2$
restricts through a single curve, where the second sheaf cohomology
vanishes. This leaves the two displayed classes. Both are fixed by
the exchange of factors.
\end{proof}

\subsection{Pairing with lifted one-forms}
Put $U=H^0(C,K_C)$. Given $\alpha,\beta\in U$ with lifts
$\widetilde\alpha,\widetilde\beta\in
 H^0(C,\Omega^1_{\cC_B}|_C)$, wedge the class
\eqref{eq:abs-class-univ} with the lifted forms on the two respective
factors. Then take the trace
\[
 H^2(C^2,\Omega^4_{X_B}|_{C^2})
 =H^2(C^2,K_{C^2})\otimes\bigwedge^2 T^*_{B,0}
 \longrightarrow \bigwedge^2 T^*_{B,0}.
\]
Write $\mathcal T(Z)$ for this value, with the sign fixed by taking
residues in the order of the factors. For the graph of a pair of
sections $(s_1,s_2)$ one obtains
\begin{equation}\label{eq:read-trace}
 \mathcal T([(s_1,s_2)])=
 (s_1^*\widetilde\alpha)_0\wedge(s_2^*\widetilde\beta)_0.
\end{equation}
Indeed in coordinates in which the two sections are $u=0$ and $v=0$
the local cohomology representative is $du/u\wedge dv/v$.
Taking both fiber residues leaves precisely the two pullbacks in
\eqref{eq:read-trace}. The same calculation works for a section in
the diagonal, using one equation of the section and the equation of
the diagonal. We will also use the corresponding single residue on
one copy of the curve.

\begin{lemma}\label{lem:period-jet}
A section of the relative Jacobian over a finite \'etale cover of $M$
gives, at a chosen point above $[C]$, a linear map $Q$ up to
multiplication by a holomorphic differential. In a normalized period
frame, with period matrix $\tau$ and a local logarithm $z$ of the
section, one has
\begin{equation}\label{eq:jet}
 \begin{gathered}
 [Q]\in\Hom(U,H^0(C,2K_C))/
   \{\,\alpha\longmapsto b\alpha\mid b\in U\,\},\\
 Q(\alpha)\equiv\alpha^t dz\pmod{\alpha U},
 \qquad T^*_{M,[C]}=H^0(C,2K_C).
 \end{gathered}
\end{equation}
For two relative divisors $D,E$ of degree zero with corresponding
maps $Q,R$, the trace of $D\boxtimes E$ is
$Q(\alpha)|_{T_{B,0}}\wedge R(\beta)|_{T_{B,0}}$, where restriction
means pullback by the differential of $B\to M$.
\end{lemma}
\begin{proof}
After a further finite cover and shrinking, the section is represented
by a relative line bundle. For instance one may rigidify at a point
of the generic curve defined over a finite extension. The cotangent
sequence at the chosen fiber is
\[
 0\longrightarrow T^*_{M,[C]}\otimes\OO_C
 \longrightarrow\Omega^1_{\cC}|_C\longrightarrow K_C
 \longrightarrow0 .
\]
The restricted Chern class maps to zero in $H^1(C,K_C)$ by its
degree. Lift it to $H^1(C,\OO_C)\otimes T^*_{M,[C]}$ and apply Serre
duality. The ambiguity is the connecting map on $U$, namely
Kodaira--Spencer contraction. Paired with $\alpha$ this is the
product $b\alpha$, since the dual of the period differential is
multiplication of differentials, up to the fixed period normalization.
This gives the first line of \eqref{eq:jet}. A lift of $\alpha$ along
$B$ exists precisely when every tangent direction from $B$ annihilates
$\alpha U$. Pairing the Chern class with this lift gives the
restriction of $Q(\alpha)$, by Serre duality. Applying this to both
factors and using the product trace proves the assertion on exterior
products.

For clarity we identify this class with the derivative of Abel
integrals, as in the description of infinitesimal invariants in
\cite[Section~2.1 and the discussion of (20)]{Vo26}. Take a tangent
$\xi$ annihilating $\alpha U$. Extend $\alpha$ with its normalized
coefficients fixed. Its periods are stationary to first order along
$\xi$, since $d\tau(\xi)\alpha=0$. On a disc in this direction
the differentials of local primitives glue along the central curve,
as their differences are differentials of periods. They give an
absolute lift of $\alpha$. Locally write the divisor as an integral
sum of sections, after choosing general effective representatives of
sufficiently large degree and taking their difference. This is possible
by relative generation in large degree and the simple zeros of a
general section. The single residue formula now gives the derivative of
the sum of Abel integrals, hence $\alpha^t dz(\xi)$. The choice of
integration origin cancels by degree zero. This proves the congruence.

In fact the difference of the two linear maps is multiplication by
one fixed $b$. If $L(\alpha)\in\alpha U$ for all $\alpha$, then
$L(\alpha)(p)=0$ whenever $\alpha(p)=0$. Thus at each $p$ evaluation
of $L$ is proportional to evaluation on $U$. Taking the ratio with a
locally nonvanishing section shows that these multipliers give a
global holomorphic differential. Changing $z$ by a period adds a map
of the form $d\tau\,b$ and gives the same class. In particular torsion
sections give zero.
\end{proof}

The Chern class description is algebraic in families. Indeed the
class given by the logarithmic differentials of the transition
functions maps to the first higher direct image of the absolute
cotangent sheaf. After shrinking, the direct images in the
cotangent sequence commute with base change and the maps have
constant rank. A lift modulo the connecting map therefore gives
an algebraic section of the quotient bundle in \eqref{eq:jet}.
In particular the class can also be used on the geometric generic
curve.

The construction extends linearly to finite complex combinations of
points. Pullbacks of line bundles from the base contribute zero to
the restricted Chern class. Thus the class depends only on the
vector in $J(\bar K)\otimes_{\Z}\C$ and the chosen local branch.

\subsection{Schiffer variations at two points}
For $p\ne q$ let
\[
 U_p=H^0(C,K_C(-p)),\qquad
 U_{pq}=H^0(C,K_C(-p-q)).
\]
In a coordinate $z$ centered at $p$, write $\alpha=f(z)\,dz$ and put
$e_p(\alpha)=f(0)$, $j_p(\alpha)=f'(0)$. Write $Q_p(\alpha)$ for the
coefficient of $Q(\alpha)$ at $p$ in the frame $(dz)^2$. On $U_p$
the values of $j_p$ and $Q_p$ both transform as quadratic
differentials, and $Q_p$ is independent of the representative in
\eqref{eq:jet}.

Take disjoint coordinate discs about $p,q$. Keep the exterior fixed
and change the identifications on the two annuli by
\[
 z_{\rm out}=z_{\rm in}+s/z_{\rm in},\qquad
 w_{\rm out}=w_{\rm in}+t/w_{\rm in}.
\]
The resulting tangent vectors $\xi_p,\xi_q$ pair with a quadratic
differential by evaluation of its coefficients at $p,q$, respectively.
For instance the first pairing is the residue after contraction with
$z^{-1}\partial_z$. These variations can be realized over a smooth
surface since deformations of a smooth curve are unobstructed. Only
their first orders enter the calculation.

For $\alpha,\beta\in U_{pq}$ use the original forms on the exterior.
On the first disc the lift along the central fiber is
$f(z)\,dz+(f(z)/z)\,ds$ for $\alpha$, and on the other disc we use
the analogous formula with $dt$. These expressions are regular and
agree with the exterior forms by the gluing rule. With these lifts
the trace on the ordered tangent pair is
\begin{equation}\label{eq:twojets}
\begin{aligned}
 \mathcal T(D\boxtimes E)(\xi_p,\xi_q)
  &=Q_p(\alpha)R_q(\beta)-Q_q(\alpha)R_p(\beta),\\
 \mathcal T(K_1K_2)(\xi_p,\xi_q)
  &=j_p(\alpha)j_q(\beta)-j_q(\alpha)j_p(\beta),\\
 \mathcal T(\Delta K_1)(\xi_p,\xi_q)&=0 .
\end{aligned}
\end{equation}
The first line follows from Lemma~\ref{lem:period-jet}. For the other
two lines start with $\alpha$ having simple zeros and choose
coordinates so that $\alpha=z\,dz$ and $\alpha=w\,dw$ on the two
discs. Such coordinates are obtained by taking square roots of local
primitives. The relative form can be kept unchanged to first order
in all the charts, since
\[
 (z+s/z)\,d_{\rm rel}(z+s/z)=z\,dz\pmod {s^2}.
\]
Extend this first order section of the Hodge bundle locally over $B$.
Its zeros give sections with zero first order displacements in the
chosen charts. At the zero over $p$ the two lifted forms therefore
give $j_p(\alpha)\,ds$ and $j_p(\beta)\,ds$, and over $q$ they give
$j_q(\alpha)\,dt$ and $j_q(\beta)\,dt$. At every other zero both
values vanish. Apply \eqref{eq:read-trace} to the ordered pairs of
zeros for $K_1K_2$, and to identical pairs for $\Delta K_1$.

The formulas are independent of this coordinate choice, since both
sides transform with the same weights. We work on the open set of
nonhyperelliptic curves. The spaces $U_{pq}$ form a vector bundle
over $C^2\setminus\Delta$, since the canonical system separates
points. In its total space the locus where $\alpha$ has simple zeros
is dense, as is seen by choosing two zeros of a general canonical
form. Thus the formulas extend to all $p\ne q$ and all
$\alpha,\beta\in U_{pq}$.

\subsection{Invariant tensors and descent}\label{sub:univ-tensors}
Put $V=J(\bar K)\otimes_{\Z}\C$. Let
$T=\sum_{i,j}a_{ij}P_i\otimes P_j\in(V\otimes V)^{G_K}$, where
$P_i$ are finite complex combinations of actual points.
Choose a common finite Galois extension over which the underlying
points and representative divisors are defined. After shrinking $M$
we obtain a finite \'etale cover $M'\to M$ on which all these data
extend. Write $D_i$ for the corresponding complex combinations of
relative divisors of degree zero. Form the cycle
$\sum a_{ij}D_i\boxtimes D_j$ on $X_{M'}$, push it down to $X$ and
divide by the degree of the cover.

On a small ball the pushforward divided by the degree is the
average over the branches. By Lemma~\ref{lem:period-jet} the trace
for each branch is the value of a fixed bilinear operation on the
corresponding conjugate of $T$. All these values agree by invariance,
even if the individual $P_i$ have no descent to $K$. In particular
if $T$ is alternating we may use an antisymmetric coefficient matrix.
The cycle is then antisymmetric, and Lemma~\ref{lem:taut-read} gives
\begin{equation}\label{eq:alt-jets}
 \sum_{i,j}a_{ij}
 \big(Q_{i,p}(\alpha)Q_{j,q}(\beta)
     -Q_{i,q}(\alpha)Q_{j,p}(\beta)\big)=0
 \qquad(\alpha,\beta\in U_{pq}).
\end{equation}
Here $Q_i$ is attached to $P_i$ and the two points can be any
distinct points of the chosen general fiber.

If a finite dimensional $G_K$-stable subspace has an invariant
nondegenerate symmetric form, choose an orthonormal complex basis
$P_1,\ldots,P_m$. The inverse form is the invariant tensor
$\sum_i P_i\otimes P_i$. The same argument, using all three lines of
\eqref{eq:twojets}, gives a constant $c$ with
\begin{equation}\label{eq:orthogonal}
 \sum_{i=1}^m Q_{i,p}\wedge Q_{i,q}=c\,j_p\wedge j_q
             \qquad\text{in }\bigwedge^2 U_{pq}^{\vee}.
\end{equation}
More generally the calculation applies to any invariant symmetric
tensor by taking its support, the image of contraction with $V^\vee$.
For one relative divisor $D$ whose external product $D\boxtimes D$
vanishes in the
rational Chow group on the covering family, the first line of
\eqref{eq:twojets} gives the same identity with $m=1$ and $c=0$
directly on that family.

\section{Kummer sections and divisors with vanishing square}
\label{sec:univ-kummer}

We first analyze the equation for one row,
\begin{equation}\label{eq:one-orth}
 Q_p\wedge Q_q=c\,j_p\wedge j_q
          \quad\text{on } U_{pq}\quad(p\ne q).
\end{equation}
The geometry of the canonical embedding separates the cases $c=0$
and $c\ne0$.

\begin{lemma}\label{lem:plane-zero}
On a nonhyperelliptic curve of genus at least four, if $c=0$ in
\eqref{eq:one-orth}, there is a $b\in U$ such that
$\alpha\mapsto Q(\alpha)-b\alpha$ has rank at most one.
If the genus is at least five, the case $c\ne0$ is impossible.
\end{lemma}
\begin{proof}
Suppose first that $c=0$. If $Q_p$ is proportional to $e_p$ for
general $p$, division by locally nonvanishing differentials gives
$Q(\alpha)=b\alpha$ as in Lemma~\ref{lem:period-jet}. Otherwise
consider the projective lines
$\ell_p=\PP\langle e_p,Q_p\rangle$ for general $p$.
Two general such lines intersect by \eqref{eq:one-orth}, since the
images of $Q_p,Q_q$ modulo $\langle e_p,e_q\rangle$ are dependent.
They cannot all coincide, because they contain the points of the
canonical curve. Fix two distinct intersecting members. A line
meeting both either lies in their plane or passes through their
intersection. By irreducibility one of these conditions holds for
the general member. The canonical curve spans $\PP(U^\vee)$, which
excludes the plane. Hence all general members contain a point
$[\lambda]$.

On $\ker\lambda$ the map $Q$ is multiplication by one meromorphic
differential $b$. Indeed the ratios $Q(\alpha)/\alpha$ agree at
general points, since $Q_p\in\langle e_p,\lambda\rangle$.
The only possible poles are in the base divisor of $\ker\lambda$,
with orders at most its multiplicities. This divisor has degree at
most one, since the canonical system separates pairs of points and
first jets. The residue theorem removes a possible single simple
pole. Now $Q-b\cdot$ vanishes on a hyperplane, as required.

Suppose next that $c\ne0$ and $g\geq5$. Write
$L_p=\langle e_p,j_p\rangle\subset U^\vee$ for the vector space of
the projective tangent line. For general $p,q$ the sum $L_p+L_q$
has dimension four. Indeed projection from $\PP L_p$ gives a
nonconstant curve in $\PP(U^\vee/L_p)$ whose differential is
generically nonzero. The nonzero bivector in \eqref{eq:one-orth}
determines its plane, so $Q_p\in L_p+L_q$. For fixed general $p$
this forces $Q_p\in L_p$. Otherwise all general tangent lines of
the projected curve pass through the fixed projection of $[Q_p]$.
A further projection from that point has differential zero, hence
is constant in characteristic zero. This would put the first image
in a line, whereas it spans a projective space of dimension
$g-3\geq2$.

Consequently, in a local coordinate $z$,
\[
 Q(f\,dz)=(A(z)f'(z)+B(z)f(z))(dz)^2 .
\]
At every point two canonical forms have independent first jets.
Solving for the coefficients using these forms shows that $A,B$ are
holomorphic locally and the identity extends to all points. At a
zero of $f$ the derivative term has the transformation law of a
quadratic differential. Hence $A$ is a global holomorphic function,
constant and nonzero by \eqref{eq:one-orth}. Dividing the formula
by $A$ and applying it to arbitrary local sections defines a
holomorphic connection on $K_C$. The coordinate formulas agree
because the global canonical sections generate all first jets.
For a nonzero meromorphic section $\omega$ the connection form
$\nabla\omega/\omega$ has residue $\operatorname{ord}_p(\omega)$
at each point $p$. Their sum is $2g-2$, contradicting the residue
theorem.
\end{proof}

If the row comes from a nonzero vector of $V$, the case $c=0$
in Lemma~\ref{lem:plane-zero} is impossible at a general point.
Indeed the kernel of $Q-b\cdot$ contains some $\alpha\ne0$, so
$Q(\alpha)|_{(\alpha)_0}=0$. Corollary~\ref{cor:directions} applies
to this single fixed vector simultaneously for every $\alpha\ne0$,
including those with multiple zeros.

\begin{lemma}\label{lem:univ-torsion}
For every prime $\ell$ the image of $G_K$ on $J[\ell]$ is
$\operatorname{Sp}_{2g}(\mathbf F_\ell)$, acting transitively on
nonzero vectors. In particular $J(K^{\ab})$ is torsion free.
\end{lemma}
\begin{proof}
Before adding any level structure, the monodromy of the universal
curve on integral first homology is the full integral symplectic
group \cite[Remark~4.5]{MO}. Removing a proper closed subset
preserves surjectivity on fundamental groups, as loops can be moved
off that subset in the smooth complex orbifold. Reduction modulo
$\ell$ is onto, since symplectic transvections generate the finite
symplectic group and lift to integral transvections. Comparison for
the finite \'etale torsion scheme gives the asserted Galois image.
Any nonzero vector can be extended to a symplectic basis, proving
transitivity. Thus this module is irreducible. The fixed space of
the commutator subgroup is stable under the whole group and cannot
be the full space, since the image is nonabelian. Hence no nonzero
point of order $\ell$ is defined over $K^{\ab}$. Taking a multiple
of prime order excludes all nonzero torsion.
\end{proof}

\begin{proposition}\label{prop:kummer}
If $g\geq5$, the generic Kummer variety $J/\{\pm1\}$ has only the
zero $K$-point. Equivalently $J(L)=0$ for every extension $L/K$ of
degree at most two.
\end{proposition}
\begin{proof}
A lift $P$ of a $K$-point of the quotient has conjugates in
$\{P,-P\}$, so $P$ is defined over an extension of degree at most
two. If $P$ is nontorsion then $P\otimes P$ gives
\eqref{eq:one-orth} by the descent calculation. Both possibilities
for $c$ have just been excluded. Lemma~\ref{lem:univ-torsion}
therefore gives $P=0$. In particular $J(K)=0$. A point over a
quadratic extension now has trace zero, so its Kummer image is
$K$-rational. This proves the equivalence and settles the conjecture
of Pirola and Farkas in \cite[Conjecture~1.8]{Vo26}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
Suppose first that on a generically finite dominant cover of $M$
a degree zero divisor $D$ is given with
$D\boxtimes D=0$ in $\CH^2(C\times C)_{\Q}$ over the function field
of the cover. After shrinking, the same rational equivalence holds
on the relative square, since its witness uses finitely many curves
and rational functions on the generic square. The last assertion of
Section~\ref{sub:univ-tensors} gives \eqref{eq:one-orth} with $c=0$.
The first part of Lemma~\ref{lem:plane-zero} and
Corollary~\ref{cor:directions} force $D$ to be torsion for every
$g\geq4$.

To pass to very general curves, choose a countable algebraically
closed field of definition for the moduli space and the universal
family. Outside the countable union of proper closed subsets defined
over this field, a complex point represents its generic point.
A nontorsion counterexample there, together with its rational
equivalence, spreads out over an irreducible variety of finite type
dominating the moduli space. Its generic divisor class remains
nontorsion. After extension to $\C$, choose a point of relative
smoothness outside the countably many proper closed loci where a
positive multiple vanishes. Cutting through this point transversely
to the fiber gives a generically finite dominant subvariety on which
the generic class is still nontorsion. Here we first shrink so that the
cycles and the divisors of the rational functions specialize properly.
Equivalently one can pull back the equality in the Chow group along
the smooth local complete intersection cut. This contradicts the
preceding paragraph.

For a line bundle algebraically equivalent to zero on $J(C)$ or on
$\Sym^2 C$, pull back along the Abel sum map or the ordering map
from $C^2$, respectively. By symmetry and the product formula for
$\operatorname{Pic}^0$ the pullback has class
$\operatorname{pr}_1^*D+\operatorname{pr}_2^*D$ with
$D\in\operatorname{Pic}^0(C)$. Its square is $2D\boxtimes D$.
Both pullbacks have finite kernel on $\operatorname{Pic}^0$, by
restriction to an Abel curve and Jacobian duality in the first case,
and by the norm in the second. This proves both assertions.
\end{proof}

\section{Alternating tensors and points over abelian extensions}
\label{sec:univ-alternating}

\begin{proof}[Proof of Theorem~\ref{thm:exterior}]
Let a nonzero invariant alternating tensor have rank $2r$.
Choose a basis $P_1,\ldots,P_{2r}$ of its support, so that the
coefficient matrix $(a_{ij})$ in \eqref{eq:alt-jets} is alternating
and invertible. At a general fiber choose a general $\alpha\in U$.
The divisor $D_\alpha=(\alpha)_0$ is reduced. For each $p\in D_\alpha$
form the column
\[
 v_p=(Q_{1,p}(\alpha),\ldots,Q_{2r,p}(\alpha))^t
                    \in\C^{2r}.
\]
The column is defined up to a nonzero common factor from the choice
of coordinate at $p$. For distinct zeros $p,q$ put $\beta=\alpha$
in \eqref{eq:alt-jets}. The two terms add to give
$2v_p^t(a_{ij})v_q=0$. Thus the span of the columns is isotropic for
a nondegenerate alternating form and has dimension at most $r$.
On the other hand Corollary~\ref{cor:directions} applied to the first
$\min(2r,2g-3)$ rows gives
\[
                   \min(2r,2g-3)\leq r .
\]
Indeed their restrictions to $D_\alpha$ are independent and the
divisor is reduced. Since $r>0$, this proves $2r\geq4g-6$.

Every finite set of vectors lies in a finite dimensional
$G_K$-stable space on which the action factors through a finite
group, by adjoining the conjugates of the underlying points.
If an irreducible constituent $W$ is not self-dual, conjugating
the complex coefficients of its vectors gives a copy of
$\overline W\simeq W^\vee$ in $V$. The evaluation pairing yields a
nondegenerate invariant alternating form on $W\oplus W^\vee$,
whose inverse is an alternating tensor of rank $2\dim W$.
Two copies of an orthogonal constituent give the same construction
using its symmetric pairing. A constituent of symplectic type
already gives a tensor of rank $\dim W$ on its own. The rank bound
therefore implies multiplicity at most one and orthogonal type for
every constituent of dimension less than $2g-3$. A constituent of
symplectic type has dimension at least $4g-6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal}]
Take $x\in J(K^{\ab})$ and a finite abelian extension over which it
is defined. The complex span of its conjugates is a sum of characters.
By Theorem~\ref{thm:exterior} these characters have values in
$\{\pm1\}$. Their projectors have rational coefficients. After
clearing denominators, each projected component is represented by
an integral sum of conjugates of $x$. The sign relations for such
a sum hold in the actual group, since the differences are torsion
and Lemma~\ref{lem:univ-torsion} excludes nonzero torsion there.
Each sum therefore gives a $K$-point of the Kummer variety.
For $g\geq5$ Proposition~\ref{prop:kummer} makes every sum zero,
and again torsion freeness gives $x=0$.

Let $g=4$. The unique quadric containing the generic canonical
curve is smooth. Its two rulings cut out classes $D_1,D_2$ of
degree three, with $D_1+D_2=K_C$. Their unordered pair is defined
over $K$, so both classes are defined over a common extension of
degree at most two. They are distinct, since each complete pencil
has dimension one by Clifford's theorem and the two projections of
the canonical curve to the ruling lines together give its embedding.
The Griffiths--Pirola class $\gamma_P=D_1-D_2$ is consequently
nonzero, and is nontorsion by Lemma~\ref{lem:univ-torsion}. The two rulings
are exchanged over $K$, since a rational degree three class on the
generic curve would contradict the strong Franchetta theorem
\cite[Theorem~5.1]{Schroer}. Denote their field of definition by $K_0$.

By \cite[Theorem~4.10, (91)]{Vo26} each rational Kummer section in
genus four becomes the image of a multiple of $\gamma_P$ after
multiplication by a nonzero integer. Lifting the equality to the
Jacobian adds at most a sign. Applying it to each projected sum
and clearing denominators gives $hx=b\gamma_P$ for integers $h>0$
and $b$. Write $\epsilon$
for the character of $K_0/K$. For every $\sigma\in G_K$ we have
\[
                 h(\sigma x-\epsilon(\sigma)x)=0 .
\]
The expression in parentheses belongs to $J(K^{\ab})$ and hence
vanishes. In particular $x$ is fixed over $K_0$. This is the
discriminant extension of the smooth quadric, since that extension
separates its two rulings. Xue's integral calculation
\cite[Remark~1.1, Lemma~1.2 and Theorem~1.3]{Xue} gives
$J(K_0)=\Z\gamma_P$, proving the asserted equality of groups.
\end{proof}

\section{The generic Jacobian with freely varying marks}\label{sec:marked}

We prove Theorem~\ref{thm:marked}. We can assume $g\geq4$ and $n\geq1$,
by Theorem~\ref{thm:universal}. Over the open set of curves without
automorphisms, the fiber of the forgetful map is the complement of the
pairwise diagonals in the ordered product of the curve. Thus
$F=K(C^n)$ and $F/K$ is regular. The finite covers used below can
ramify along arbitrary divisors, including divisors involving several
marks. We shrink the base to make any specified finite collection of
these covers \'etale.

\subsection{Differentials in the marked directions}

Write $S=p_1+\cdots+p_n$ on a general fiber, and put $U=H^0(C,K_C)$.
After choosing local coordinates write $e_i(\alpha)$ for evaluation
of the coefficient of $\alpha$ at $p_i$. Use $e_q$ at a point $q$
outside $S$, set $U_q=\ker e_q$, and write $j_q$ for the derivative of
the coefficient at $q$. We use $j_q$ on $U_q$, where it transforms
as the coefficient of a quadratic differential. Denote by $\partial_i$
the tangent that moves just $p_i$ at unit speed in its coordinate.

An element $P$ of $J(\overline F)\otimes_{\Z}\C$ is a finite linear
combination of actual points. We use the same constant coefficients
on their local logarithms. The marked version of \eqref{eq:jet} is
\begin{equation}\label{eq:marked-jet}
 Q:U\longrightarrow H^0(C,2K_C+S),\qquad
 Q(\alpha)\equiv\alpha^t dz_P\pmod{\alpha U}.
\end{equation}
Indeed the tangent space is $H^1(C,T_C(-S))$. Its dual is the space
on the right, and the period matrix comes from the space with all
marks forgotten. Thus changing logarithms adds multiplication by a
holomorphic differential, as in Lemma~\ref{lem:period-jet}. The same
description applies to a relation among the points modulo torsion,
since a torsion logarithm is a rational combination of periods.
We choose representatives using the logarithms.

Put $a_i(\alpha)=Q(\alpha)(\partial_i)$ and denote evaluation of the
quadratic differential away from $S$ by $Q_q(\alpha)$. The functional
$a_i$ records the simple pole coefficient at $p_i$, up to the fixed
sign of the connecting map. In fact $\partial_i$ is the image of a
tangent vector at $p_i$ under the connecting map for
$0\to T_C(-S)\to T_C\to T_C|_S\to0$, which pairs by residues.
In particular $Q(\alpha)$ is holomorphic exactly when all $a_i(\alpha)$
vanish. Evaluation $Q_q$ is the pairing with the Schiffer variation
$\xi_q$ supported at $q$, with all marks fixed outside the gluing disc.

For $T_j=Np_j-K_C$ denote the representative by $Q^j$. We have
\begin{equation}\label{eq:marked-taut}
 Q^j(\alpha)(\partial_i)=N\delta_{ij}e_i(\alpha),\qquad
 Q^j_q|_{U_q}=-j_q|_{U_q}.
\end{equation}
The first equality follows by differentiating the Abel map. For the
second, use the computation of \eqref{eq:twojets} with just the
variation at $q$. For general $\alpha\in U_q$ the canonical divisor
of $\alpha$ has simple zeros. In a coordinate with $\alpha=z\,dz$,
the gluing $z_{\rm out}=z_{\rm in}+t/z_{\rm in}$ keeps the relative
differential unchanged to first order. Its zeros are stationary in
their charts. The absolute lift has the extra term $dt$ at $q$, and
has zero value on the other zero sections and the fixed marked
sections in this direction. Thus the canonical divisor contributes
$j_q(\alpha)$, giving the indicated minus sign for $T_j$. Linearity
gives the formula throughout $U_q$.

The $T_j$ are independent over $\C$ by the first formula.

\subsection{Two variations with at least one moving mark}

Conjugation on $J(\overline F)\otimes_{\Z}\C$ will always act on the
scalar coefficients alone. Both sets of logarithms in the following
lemma are holomorphic.

\begin{lemma}\label{lem:marked-pair}
Let $P_1,\ldots,P_m$ be complex combinations of points such that
$\sum_k P_k\otimes\overline{P_k}$ is Galois invariant.
Collect the representatives of the $P_k$ and $\overline{P_k}$ in
two columns $Q,R$, and their values on $\partial_i$ in $A_i,B_i$,
respectively. Write $\langle\, ,\,\rangle$ for the bilinear dot product
on $\C^m$. For each $i$ there is a constant $c_i\in\C$ such that for
general $q$ outside $S$ and $\alpha,\beta\in U_q$ one has
\begin{equation}\label{eq:mixedmarked}
 \begin{aligned}
 &\langle A_i(\alpha),R_q(\beta)\rangle
       -\langle Q_q(\alpha),B_i(\beta)\rangle\\
 &\hspace{15mm}=c_i e_i(\alpha)j_q(\beta)
       -\overline{c_i}\,j_q(\alpha)e_i(\beta).
 \end{aligned}
\end{equation}
For $i\ne j$ there is a constant $d_{ij}\in\C$ such that for all
$\alpha,\beta\in U$ one has
\begin{equation}\label{eq:verticalmarked}
 \begin{aligned}
 &\langle A_i(\alpha),B_j(\beta)\rangle
       -\langle A_j(\alpha),B_i(\beta)\rangle\\
 &\hspace{15mm}=d_{ij} e_i(\alpha)e_j(\beta)
       -\overline{d_{ij}}\,e_j(\alpha)e_i(\beta).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Take a smooth open $B\subset\mathcal M_{g,n}$ as above and put
$X=\mathcal C_B\times_B\mathcal C_B$. On a common finite Galois
cover of $B$ represent the actual points by divisors of relative
degree zero. The first marked section allows rigidification of the
Picard scheme, and the divisors on the generic curve spread out after
shrinking. Form the sum of ordered exterior products with the given
coefficients, using the same divisors in both factors. Push down to
$X$ and divide by the degree of the cover. This gives a cycle $Z$
with complex coefficients. On a small ball its value under the test
of \eqref{eq:read-trace} is the average of the values on all branches.
These values agree by Galois invariance of the tensor, since the
test on degree zero divisors is bilinear in the point classes by
\eqref{eq:marked-jet}. Interchanging the factors of $X$ conjugates
the coefficients of $Z$.

We give the details of the additional classes that occur with marks.
Write $K_h$ for the relative canonical class from factor $h$, $\Delta$
for the diagonal, and $D_{i,h}$ for the divisor on which the point
of factor $h$ equals $p_i$. In the test it suffices to consider
products of two classes from
\begin{equation}\label{eq:marked-classes}
                  K_1,\ K_2,\ \Delta,\ D_{i,1},\ D_{i,2}
                         \quad(1\leq i\leq n).
\end{equation}
To see this, let $Y$ be the inverse image of $B$ under the map
$\overline{\mathcal M}_{g,n+2}\to\overline{\mathcal M}_{g,n}$
forgetting the last two marks. Keeping each new mark separately and
stabilizing gives a proper birational morphism $\rho:Y\to X$.
Away from the sections $(p_i,p_i)$ it is an isomorphism. There each
collision inserts a rational tail with exactly three special points,
so there is a unique stable lift, also for two disjoint collisions.
The morphism there is proper and quasi-finite with normal target.

Take a cycle representing the Chow pullback $\rho^*[Z]$ on the smooth
space $Y$ and close it in the compact moduli stack. We may average
with its transform under exchange of the two new markings and
conjugation of the coefficients. By
\cite[Theorem~1.5(1)]{CLP}, its degree four cohomology class is
tautological for every $n$. We first average the tautological
expression in the complexification of rational cohomology on the
compact stack, so that exchanging the factors conjugates its
coefficients. As in Section~\ref{sec:tests}, use the $(2,2)$ component
on the compact stack, restrict to $Y$, and push forward to $X$.
This gives the corresponding equality in analytic Dolbeault
cohomology $H^2(X^{\rm an},\Omega^2_{X^{\rm an}})$ for $Z$, since
$\rho_*\rho^*[Z]=[Z]$.
Indeed proper pushforward on Dolbeault currents commutes with
$\bar\partial$ and takes the integration current of a cycle to that
of its cycle pushforward. This justifies the use of the absolute
differentials in the test after the proper map.

For clarity, use the decorated boundary generators and the forgetful
formulas of \cite[Propositions~2.13--2.14 and Section~2.6]{Lian}.
Off the sections $(p_i,p_i)$ the boundary divisors that meet this open
are precisely the pairwise collisions in \eqref{eq:marked-classes}.
For the morphism $\pi$ forgetting the last mark $*$ and the
corresponding collision divisor $D_{i,*}$ the formulas are
$\pi^*\psi_i=\psi_i-D_{i,*}$ and
$\pi^*\kappa_a=\kappa_a-\psi_*^a$.
Thus the cotangent classes of the new points
are the $K_h$ plus collision divisors, and the old ones are pulled
back from $B$ up to collision divisors. The same formulas express
the $\kappa$ classes using classes from $B$ and powers of the new
cotangent classes. On a single boundary divisor the three special
points of the tail have no moduli. The attaching point on the main
component is either an old mark or the remaining point of the
diagonal, so the same description applies to its decorations.
Two disjoint collisions give an intersection of divisors. By Chow
localization the possible differences on returning to $X$ are
multiples of $D_{i,1}D_{i,2}$, the classes of the omitted sections.
Terms with a positive codimension factor from $B$ vanish upon
restriction to the fiber in the test, as do products pulled back
from one curve, by cohomological dimension. This proves the claim
about \eqref{eq:marked-classes}. All these operations are defined
over $\Q$ on cycle coefficients and commute with interchange after
using the two possible orders of forgetting symmetrically.

Use the ordered tangent pair $(\partial_i,\xi_q)$. For forms in $U_q$
use the lifts from \eqref{eq:twojets} at $q$ and the unchanged forms
in the direction $\partial_i$. Products involving only the canonical
classes and the diagonal have no marked variation. A graph of two
old marks, including a repeated mark obtained by intersecting the
diagonal with a marked divisor, has zero value in the Schiffer
direction. The only surviving products are $D_{i,1}K_2$ and
$K_1D_{i,2}$. By the canonical divisor calculation in
\eqref{eq:marked-taut} their values on the ordered pair are
$e_i(\alpha)j_q(\beta)$ and $-j_q(\alpha)e_i(\beta)$.
This proves \eqref{eq:mixedmarked}. On $(\partial_i,\partial_j)$
the curve is fixed and every differential lifts. Only
$D_{i,1}D_{j,2}$ and $D_{j,1}D_{i,2}$ contribute, giving
\eqref{eq:verticalmarked} with the same order convention.
\end{proof}

\section{Small representations after adding marks}\label{sec:markeddegrees}

Put $K=\C(\mathcal M_g)$ and $F=K(C^n)$, with $n\geq0$.
Choose an algebraic closure $\overline F$ containing $\overline K$
and write $G_F$ and $G_K$ for the absolute Galois groups.
We first compare the representations in the two point groups.
The comparison uses only the marked differential identities and the
independence of the logarithmic derivatives in every canonical
direction.

\begin{theorem}\label{thm:marked-transfer}
Suppose $g\geq4$. Every nontrivial irreducible $G_F$-subrepresentation
of $J(\overline F)\otimes_{\Z}\C$ of dimension at most $g-3$ lies in
\[
                    J(\overline K)\otimes_{\Z}\C .
\]
In these dimensions the nontrivial irreducible subrepresentations
are exactly those obtained from $G_K$ by inflation.
\end{theorem}

We need a bound on the fixed divisor of a linear system defined over
the generic marked field. We use vector space dimensions for linear
systems.

\begin{lemma}\label{lem:marked-bases}
Let $H\subset H^0(C_{\overline F},K_C)$ be a $G_F$-stable
$\overline F$-linear subspace of dimension at least two. Its base
divisor $D$ is supported on the marks and
\[
                         \deg D\leq g-\dim H .
\]
\end{lemma}

\begin{proof}
The divisor $D$ descends to $F$ and $h^0(K_C-D)\geq2$.
By the strong Franchetta theorem \cite[Theorem~5.1]{Schroer},
\[
                      D\sim aK_C+P-P'
\]
with $a\in\Z$ and $P,P'$ effective sums of marks with disjoint
supports. After fixing the underlying curve and the marks in $P$,
the marks in $P'$ are independent general points. Each such point of
multiplicity $d$ imposes $\min(d,h^0)$ conditions on the remaining
space of sections. Indeed in characteristic zero the Wronskian of
a basis is nonzero, so the vanishing sequence at a general point
starts at zero and has no gaps.

If $a\geq2$, or if $a=1$ and $P\ne0$, then $aK_C+P$ is nonspecial.
Subtracting $P'$ leaves it nonspecial whenever it still has a
section, by the preceding count and Riemann--Roch. This contradicts
$h^0(K_C-D)\geq2$. The same argument applied to $K_C-D$ excludes
$a<0$, since $D$ is effective. For $a=1$ and $P=0$, effectivity
gives $\deg P'\leq g-1$, whence $h^0(K_C-D)=h^0(P')=1$.
Thus $a=0$. If $\deg P\geq g$, then $P$ is nonspecial by applying
the count to the canonical system, again a contradiction.
For $\deg P<g$ we have $h^0(P)=1$. As $D+P'\sim P$, disjointness
forces $P'=0$ and $D=P$ as divisors. Finally
$\dim H\leq h^0(K_C-D)=g-\deg D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:marked-transfer}]
Take $n\geq1$ and let $W$ be such a representation of dimension $m$.
Its action factors through a finite group, since a basis involves
only finitely many algebraic points. Choose a unitary basis
$P_1,\ldots,P_m$ for an invariant Hermitian inner product.
Then $\sum_k P_k\otimes\overline{P_k}$ is invariant, where the bar
conjugates the scalar coefficients. Use $Q,R,A_i,B_i$ and the bilinear
pairing of Lemma~\ref{lem:marked-pair}. The $P_k$ are independent
together with the $T_j=Np_j-K_C$, since the latter are invariant
and $W$ contains no invariant vector. The same holds for the conjugate
list. For each list, Corollary~\ref{cor:directions} applies
simultaneously to all nonzero $\alpha\in U$ on a general fiber.
The bound on the incidence of relations is
$2g+(m+n)-2-(3g-3+n)=m-g+1\leq-2$.
In particular no nonzero linear combination of the rows, including
the marked rows $Q^j$, can take $\alpha$ into $\alpha U$.

\smallskip
\noindent\emph{The kernels at a mark.}
Fix $i$, put $U_i=\ker e_i$, and set
\[
 r=\rk(A_i|_{U_i}),\qquad s=\rk(B_i|_{U_i}),\qquad
 H_i=U_i\cap\ker A_i,\qquad V_i=B_i(U_i).
\]
Interchanging the two lists if necessary, assume $r\leq s$.
Suppose $s>0$. We have $\dim H_i=g-1-r\geq2$.
At the geometric generic point $H_i$ is defined over $F$. In fact
the derivative in the direction of the moving mark is the pullback
of invariant differentials on the fixed Jacobian. It is algebraic
and is insensitive to the period ambiguity in \eqref{eq:marked-jet}.
The Galois group only changes the basis of the rows, and the choice
of a nonzero tangent at the mark only scales the map. Thus
Lemma~\ref{lem:marked-bases} applies. On a general fiber the base
divisor $D_i$ of $H_i$ satisfies
\begin{equation}\label{eq:marked-base-bound}
                    p_i\leq D_i,\qquad \deg D_i\leq r+1 .
\end{equation}
Indeed the generic subspace and divisor spread out after shrinking,
and generation off the fixed divisor persists by properness of the
curve family.

For $v\in V_i$ write $Q_v(x)=\langle Q(x),v\rangle$. If $x\in H_i$,
choose $y\in U_i$ with $B_i(y)=v$. Formula~\eqref{eq:verticalmarked}
gives $\langle A_j(x),v\rangle=0$ for every $j\ne i$, and this also
holds for $j=i$. Thus $Q_v(x)$ is holomorphic. For general $q$,
\[
                         B_i(U_i\cap U_q)=V_i .
\]
Indeed $\ker(B_i|_{U_i})$ has dimension $g-1-s\geq2$, so one can
change $y$ by an element of that kernel to make it vanish at $q$.
Using such a $y$ in \eqref{eq:mixedmarked} gives $Q_v(x)(q)=0$
whenever $x\in H_i\cap U_q$. Consequently
\begin{equation}\label{eq:marked-multiplier}
                        Q_v(x)=b_v x\qquad(x\in H_i)
\end{equation}
for a meromorphic differential $b_v$ depending linearly on $v$.
To see this, divide by one fixed nonzero member of $H_i$. At general
$q$ the two evaluations on $H_i$ are proportional, so the same
quotient works for every member.

\smallskip
\noindent\emph{Specializing the moving point to the mark.}
We claim that $Q_v(x)$ vanishes at $p_i$ for every $x\in H_i$.
In a coordinate $z$ centered at $p_i$ used also to evaluate at $q$,
the two matrices have Laurent expansions
\[
       Q_q=\frac{\epsilon A_i}{z(q)}+Q_0+O(z(q)),\qquad
       R_q=\frac{\epsilon B_i}{z(q)}+R_0+O(z(q)).
\]
The common factor $\epsilon$ comes from the same residue pairing
in \eqref{eq:marked-jet}. The polar parts on the left of
\eqref{eq:mixedmarked} cancel identically as bilinear forms on
$U\times U$. We may therefore take the limit on the moving spaces
$U_q\times U_q$ simply by evaluating the regular part on
$U_i\times U_i$. More explicitly, any $x,y\in U_i$ extend to
holomorphic families in $U_q$ by subtracting multiples of a fixed
form nonzero at $p_i$. The right side tends to zero, giving
\[
            \langle A_i(x),R_0(y)\rangle
                     =\langle Q_0(x),B_i(y)\rangle .
\]
For $x\in H_i$ this is precisely the claimed vanishing.
Together with \eqref{eq:marked-multiplier} it gives
$b_v\in H^0(K_C+D_i-p_i)$. By Riemann--Roch and
\eqref{eq:marked-base-bound},
\[
 \dim\frac{H^0(K_C+D_i-p_i)}{H^0(K_C)}
          =\max(0,\deg D_i-2)\leq\max(0,r-1)<s .
\]
Some nonzero $v\in V_i$ therefore has $b_v$ holomorphic.
Applying \eqref{eq:marked-multiplier} to any nonzero $x\in H_i$
contradicts Corollary~\ref{cor:directions}. Hence for every mark
\[
                    A_i=\lambda_i e_i,\qquad B_i=\mu_i e_i
                       \quad(\lambda_i,\mu_i\in\C^m).
\]

\smallskip
\noindent\emph{Removing the evaluation terms.}
Suppose $\mu_i\ne0$. For $x\in U_i\cap U_q$ choose $y\in U_q$
with $e_i(y)=1$, using separation of distinct points by the
canonical system. Equation~\eqref{eq:mixedmarked} yields
\[
              Q_{\mu_i}(x)(q)=\overline{c_i}\,j_q(x).
\]
Subtract $\sum_j\langle\lambda_j,\mu_i\rangle Q^j/N$ from
$Q_{\mu_i}$ to obtain a map $Q^0$ into holomorphic quadratic
differentials. By \eqref{eq:marked-taut} there is a scalar $d$
independent of $q$ such that $Q^0(x)(q)=d\,j_q(x)$ on
$U_i\cap U_q$. Now $Q^0+dQ^i$ is holomorphic on inputs in $U_i$
and vanishes at general $q$ on $U_i\cap U_q$. As in
\eqref{eq:marked-multiplier}, it acts on $U_i$ by a single
meromorphic differential. The base divisor of $U_i$ is exactly
$p_i$, by the canonical embedding. A differential with at most
one simple pole is holomorphic by the residue theorem.
This contradicts Corollary~\ref{cor:directions} since the coefficients
on the original rows are $\mu_i\ne0$. Interchanging the lists now
gives $\lambda_i=0$ as well.

\smallskip
\noindent\emph{Passage to the constant field.}
We explain why the vanishing suffices even for complex combinations
of points. Take a common finite field of definition of the points
over $F$ and form its compositum with $\overline K$ inside
$\overline F$. On a smooth open model $Y$ over $\overline K$ the
points give morphisms to $J_{\overline K}$. Select a rational basis
of their span modulo constant maps, represented by $a$ such maps,
and write $f:Y\to J_{\overline K}^{\,a}$ for their product.

The differences $f(y)-f(y')$ generate $J_{\overline K}^{\,a}$ as
an abelian variety. Indeed the generic Jacobian is absolutely simple
with geometric endomorphism ring $\Z$, by full symplectic monodromy.
By complete reducibility any proper abelian subvariety of this power
is killed by a nonzero integral combination of the projections.
This would make the corresponding combination of our maps constant.
Thus a sum of finitely many differences gives a dominant map from
a power of $Y\times Y$. In fact the closures of these successive sums
are nested irreducible varieties containing zero, and on stabilizing
they form the abelian subvariety generated by the differences.
It follows that $f^*$ is injective on invariant differentials.
A form killed by $f^*$ pulls back to zero along the dominant map
by additivity, hence vanishes in characteristic zero.

The marked directions span the relative tangent space where the
cover is \'etale. The vertical vanishing above therefore gives
relations of differentials on $Y$. In an algebraic frame of invariant
forms these relative pullbacks are algebraic. Vanishing on the
analytic open therefore persists on the geometric generic fiber.
For each row, apply injectivity
to the invariant form on the power whose components are one fixed
nonzero differential multiplied by the coefficients of the row in
the chosen basis. All these coefficients vanish. Hence $W$ consists
of complex combinations of constant points. Finally $F/K$ is regular,
so $G_F\to G_K$ is surjective. This proves the theorem.
\end{proof}

\subsection{Descent and the integral lattice}

Fix algebraic closures $\overline K\subset\overline F$.
Regularity of $F/K$ gives
\begin{equation}\label{eq:marked-constants}
 \overline K\cap F^{\ab}=K^{\ab},\qquad
 J(\overline K)\cap J(F^{\ab})=J(K^{\ab}).
\end{equation}
Indeed, every finite Galois extension of $K$ keeps its Galois group
after compositum with $F$, by geometric integrality of $C^n$.
Thus restriction onto $\Gal(\overline K/K)$ is surjective, and
it maps the closed commutator subgroup onto the closed commutator
subgroup. Taking fixed fields yields the first equality, and
descent of the coordinates of a point gives the second. In particular
$J(F^{\ab})$ is torsion free. Every geometric torsion point is
already over $\overline K$ because each $J[r]$ is finite over $K$,
and Theorem~\ref{thm:universal} gives torsion freeness over $K^{\ab}$.

\begin{proof}[Proof of Theorem~\ref{thm:marked}]
Let $P\in J(E)$ for a finite abelian extension $E/F$ of degree $l$.
Put
\[
 H=\Gal(E/F),\qquad
 P_0=[l]P-\sum_{\gamma\in H}\gamma P.
\]
In the complexification of the group generated by the conjugates,
$P_0$ is a sum of vectors belonging to nontrivial characters.
By Theorem~\ref{thm:marked-transfer} with $m=1$ all these vectors
belong to $J(\overline K)\otimes_\Z\C$. This implies that the
actual point $P_0$ belongs to $J(\overline K)$. Indeed the quotient
$J(\overline F)/J(\overline K)$ is torsion free, since multiplication
by any nonzero integer is finite. It therefore injects into its
complexification, in which the image of $P_0$ is zero.
By \eqref{eq:marked-constants} we have $P_0\in J(K^{\ab})$.

Set $L=F$ if $g\geq5$ and $L=FK_0$ if $g=4$. The trace term belongs
to $J(F)$, and Theorem~\ref{thm:universal} gives $[l]P\in J(L)$.
For every automorphism over $L$ the difference between its translate
of $P$ and $P$ is an $l$-torsion point in $J(F^{\ab})$. It vanishes
by torsion freeness. Hence $J(F^{\ab})=J(L)$.

Schr\"oer's strong Franchetta theorem \cite[Theorem~5.1]{Schroer}
states that the marked points and the canonical class freely generate
the rational points of the Picard scheme of the generic pointed curve
for $g\geq3$ and every $n\geq0$. Its degree zero part gives
\[
 J(F)=
 \left\{\sum_i a_i p_i-bK_C:
       a_i,b\in\Z,\ \sum_i a_i=Nb\right\}.
\]
This proves the assertion for $g\geq5$ and determines the invariant
subgroup in genus four.

Assume $g=4$. Regularity shows that $FK_0/F$ is quadratic, with
involution $\sigma$ interchanging $D_1,D_2$. Put $\delta=D_1-D_2$,
so $D_1+D_2=K_C$ and $J(K_0)=\Z\delta$ by
Theorem~\ref{thm:universal}. For $P\in J(FK_0)$, the point $P_0$
above is now $P-\sigma P\in\Z\delta$. Combining it with $P+\sigma P$
gives integers $a_i,b,m$ such that
\begin{equation}\label{eq:marked-halving}
          2P=\sum_i a_i p_i-bK_C+m\delta,\qquad
                         \sum_i a_i=6b .
\end{equation}

Each $a_i$ is even. In fact, $FK_0=K_0(C^n)$, so we can keep the
other $n-1$ points generic and pass to an algebraic closure of their
function field over $K_0$. In the remaining variable $P$ gives a
rational map from the smooth projective curve to its Jacobian,
which extends by properness. Subtracting its value at a geometric
base point gives a morphism inducing a homomorphism $\phi_i:J\to J$
over this larger field. By \eqref{eq:marked-halving} and the
universal property of the Jacobian, $[2]\phi_i=[a_i]$. On the
nonzero group $J[2]$ the left side vanishes, proving the parity.

Write $a_i=2u_i$ and $\sum_i u_i=3b$. The degree zero class
\[
              H_0=P-\sum_i u_i p_i+bD_1
\]
satisfies $2H_0=(m+b)\delta$. Since multiplication by two is finite,
$H_0$ is algebraic over $K_0$. The extension $K_0(C^n)/K_0$ is
regular, so $H_0\in J(K_0)=\Z\delta$. This yields the required
integral expression in the marks and the two rulings. Conversely
every such expression of degree zero is defined over $FK_0$.

Varying a single mark in a relation forces its coefficient to be
zero by the induced homomorphism on the Jacobian. The only remaining
possible relation is a multiple of $\delta$, which has infinite
order. Thus the displayed coefficient lattices in
Theorem~\ref{thm:marked} have ranks $n$ and $n+1$, respectively.
The involution exchanges the two ruling coefficients, so its fixed
subgroup is given by equality of those coefficients. On classes
$\sum_i a_i p_i-bD_1-cD_2$ the map $b+c\bmod 2$ has kernel
$J(F)+\Z\delta$, since
$bD_1+cD_2=\frac{b+c}{2}K_C+\frac{b-c}{2}\delta$
has integral coefficients on the right exactly when $b,c$ have
the same parity. The map is onto for $n\geq1$, as witnessed by
$3p_1-D_1$, with $2(3p_1-D_1)=T_1-\delta$. This proves the index two
assertion.
\end{proof}

\section{Fields of definition and canonical divisors}\label{sec:degrees}

Return to the unpointed curve over $K=\C(\mathcal M_g)$. Write
$N=2g-2$ and recall that $d_g$ is the least degree of a nonzero
point of $J$ over $K$.

\begin{theorem}\label{thm:degree}
Suppose $g\ge5$. There are nontorsion points of degree exactly $2g-2$.
If every nonzero irreducible constituent of $V$ has dimension at least
$r$, then
\[
                     d_g\ge\min\{r+1,2^{2g}-1\}.
\]
\end{theorem}
\begin{proof}
For a nontorsion point of degree $l$, the sum of its $l$ conjugates
lies in $J(K)=0$ by Theorem~\ref{thm:universal}. Hence their complex
span is a nonzero representation of dimension at most $l-1$.
A nonzero torsion point has a multiple of prime order $\ell$, with
$\ell^{2g}-1$ conjugates by Lemma~\ref{lem:univ-torsion}.

Choose any nonzero canonical differential over $K$. Its divisor $D$
is a single closed point of degree $N$, since every closed point has
degree divisible by $N$ by \cite[Theorem~5.1]{Schroer}. For distinct
geometric points $p,q$ of $D$ the class $[p-q]$ is nonzero, since a
function with divisor $p-q$ would have degree one. Its degree of
definition is at most $N(N-1)<2^{2g}-1$, so it cannot be torsion. The
$N$ conjugates $[Np-D]$ are consequently distinct, and each is
nontorsion by the same degree bound.
\end{proof}

\subsection{Evaluations at the zeros of a differential}
Put $h=g-1$. Let $W_0$ be an irreducible
constituent of $V$ of dimension $1\le m\le 2h-6$. It is orthogonal
by Theorem~\ref{thm:exterior}. Take an orthonormal basis and
representatives $Q_1,\ldots,Q_m$ as in \eqref{eq:jet}. We work on
the geometric generic curve over $\overline K$ and set
$U=H^0(C_{\overline K},K_C)$. The two-point identity
\eqref{eq:orthogonal} holds there, since it is algebraic on the
bundle with fibers $U_{pq}$ over distinct pairs. The same passage
to the geometric generic point applies to the dimension estimates of
Theorem~\ref{thm:contact}. The incidence of relations, after removing
the uniquely determined $b$, is a rank condition expressed by
\eqref{eq:jet} and hence algebraic on a common finite cover.
In particular $Q_1(\alpha),\ldots,Q_m(\alpha)$ are independent
modulo $\alpha U$ for general $\alpha$ by Corollary~\ref{cor:directions}.

Use local parameters to write values as scalars. If $c$ in
\eqref{eq:orthogonal} is zero, set $s=m$ and
$F_p=(Q_{1,p},\ldots,Q_{m,p})^t$. Otherwise set $s=m+1$ and append
the last entry $\sqrt{-c}\,j_p$ to this column. Thus
$F_p:U\to H=\overline K^{\,s}$, where $H$ has the standard symmetric bilinear form.
Put
\[
 B_{pq}(x,y)=\langle F_p(x),F_q(y)\rangle
                   -\langle F_q(x),F_p(y)\rangle .
\]
For $p\ne q$ this vanishes on $U_{pq}\times U_{pq}$. Changes of
parameter multiply $F_p$ by a nonzero scalar and add a vector times
$e_p$. These operations preserve the vanishing.

For general $\alpha\in U$ its zero divisor $D$ consists of $N$ distinct
points. The vectors $v_p=F_p(\alpha)$ for $p\in D$ span $H$.
For the first $m$ rows this follows from independence modulo
$\alpha U$, since the kernel of restriction to $D$ is $\alpha U$.
If the last row is present, it is independent of those rows by
\[
       \sum_{p\in D}\frac{\theta(p)}{j_p(\alpha)}
       =\sum_{p\in D}\operatorname{Res}_p\frac{\theta}{\alpha}=0
                       \qquad (\theta\in H^0(C_{\overline K},2K_C)).
\]
Replacing the numerators by $j_p(\alpha)$ gives $N$.

We record why for general $D$ every $s$ of the $v_p$ form a basis
and every $g-1$ of the $e_p$ are independent. The canonical curve is
embedded. We give the monodromy argument also for later use. It works on
the smooth embedded open of any birational nondegenerate curve of
degree greater than one in projective space of dimension at least
two. The monodromy of transverse hyperplane sections is
doubly transitive, since the incidence of hyperplanes through two
ordered distinct points is a projective bundle over the space of
such pairs. It also contains a transposition. Indeed at a general
point the vanishing sequence is ordinary, so a general tangent
hyperplane has contact exactly two there. At such a pair the
projection of the tangency incidence to the dual space is immersive
with tangent image the variations of hyperplane passing through the
contact point. This follows by differentiating the value and first
derivative equations, since the second derivative is nonzero. Thus
the dual is a hypersurface and its tangent space at a general smooth
point recovers the unique contact point. The simple tangency gives
a transposition by local inertia. Consequently the monodromy is the
full symmetric group.

The incidence of any prescribed number of ordered distinct zeros is
therefore irreducible. A nonzero minor for one choice of $s$ columns
gives nonvanishing for every choice on a general section. The same
argument applies to the evaluations since the forms vanishing on $D$
span $\overline K\alpha$. Moreover for $r\leq g-1$ the incidence of $r$ ordered
zeros dominates $C_{\overline K}^r$ since it has dimension $g-1$ and a general fiber
over its image has dimension $g-1-r$ by independence of the evaluations.

\subsection{The span of an orbit on the curve}

The next estimate is sharp. The proof also works for the generic
curve in genus three. We shall use the strong Franchetta theorem
for $g\ge3$ and the full symplectic monodromy of the generic curve,
as in Lemma~\ref{lem:univ-torsion}. The latter argument applies in
genus three as well, since the general curve still has trivial
automorphism group.

\begin{theorem}\label{lem:large-orbit}
Let $g\ge3$ and let $S$ be any nonempty finite $G_K$-stable set
of distinct points of the generic curve over $\overline K$. Put
$A_p=[Np-K_C]$ for $p\in S$. Then
\[
       \dim_\C\langle A_p:p\in S\rangle
                        \ \geq\ N-1=2g-3
     \quad\text{in }J(\overline K)\otimes_\Z\C .
\]
If $|S|=N$, the only relation up to scaling is $\sum_{p\in S}A_p=0$.
In particular no stable subspace of dimension at most $N-2$
contains even one $A_p$ for any geometric point $p$.
\end{theorem}
\begin{proof}
We also write $S$ for the reduced divisor and $r$ for its degree.
By \cite[Theorem~5.1]{Schroer} we have $N\mid r$ and
$S\sim(r/N)K_C$. Thus $\sum A_p=0$. Write $m_0$ for the rank
in the statement. The space of rational relations with coefficient
sum zero has dimension $s=r-m_0-1$. Indeed the vectors come from
actual points and the relation with all coefficients one has
nonzero coefficient sum.

For such a relation $c=(c_p)$, choose a positive integer $l$ so
that $l\sum c_p p$ is an integral principal divisor, say $(f)$.
This is possible by clearing denominators and torsion, since
$\sum c_p=0$. Put $\omega_c=df/(lf)$, with the derivative taken
on the curve. Taking common multiples shows that this construction
is independent of the choices, linear and compatible with Galois
conjugation. The residues are $c_p$. After extending scalars to
$\overline K$ we obtain a space $\mathcal T\subset H^0(K_C+S)$
of dimension $s$, defined over $K$ by descent.

We claim that
\begin{equation}\label{eq:log-span}
                       \dim(U\cdot\mathcal T)\le r .
\end{equation}
Spread out the ordered points and the functions for a basis of
relations over a common generically finite cover of the moduli space.
At a general point the marked curve gives a pullback on cotangent
spaces
\[
     \varphi:H^0(C,2K_C+S)\longrightarrow H^0(C,2K_C).
\]
Here the cover is \'etale locally and the unmarked family identifies
its tangent space with that of moduli. Thus $\varphi$ is the
identity on the holomorphic part and $\dim\ker\varphi=r$.
In local charts fixing the marks the logarithmic derivative of $f$
in any base direction is regular, since $f$ is a power of the
local parameter times a unit near each mark. The differences on
overlaps are the contractions of the marked Kodaira--Spencer
cocycle with $df/f$. Their class in $H^1(C,\OO_C)$ is therefore
zero. Pairing with any canonical differential gives
$U\cdot\mathcal T\subset\ker\varphi$ by Serre duality. The rank
inequality passes to the geometric generic fiber.

Suppose $m_0\le N-2$, so $s\ge r-N+1$. If $r=N$ and $s=1$,
transitivity on $S$ and the rationality of the relation line imply
that a generator has entries $\pm1$ after scaling. Indeed the finite
group acts on the line by rational roots of unity. The two signs
occur equally often. Let $S_+,S_-$ be the two half divisors.
The class $[S_+-S_-]$ is torsion with orbit of size at most two,
so it is zero by Lemma~\ref{lem:univ-torsion}. The common class of
$S_+$ and $S_-$ is then $K$-rational of degree $N/2$, contradicting
the strong Franchetta theorem.

Remove the fixed divisor of $\mathcal T$ and write $M$ for the
generated line bundle. This does not change the dimension in
\eqref{eq:log-span}. If $r=N$ and $s\ge2$, $M$ has positive degree
and is defined over $K$, so $\deg M\ge N$. A general two-dimensional
subspace of the system generates $M$, since the condition that both
sections vanish at a given point imposes two conditions. Tensoring
its evaluation sequence by $K_C$ gives
\[
              \dim(U\cdot\mathcal T)\ge 2g-h^0(K_C-M)
                                     \ge 2g-1>r .
\]

It remains to treat $r\ge2N$. Now $s\ge r-N+1>g$ and
$N<\deg M\le N+r$. In particular $h^1(M)=0$. The morphism
defined by $\mathcal T$ is birational onto its image. Otherwise
the normalization of its image has genus less than $g$ by
Riemann--Hurwitz. Positive genus is impossible by simplicity of
the geometric generic Jacobian, since pullback from that curve
has finite kernel. In genus zero the normalization is defined over
$K$ and has a unique geometric Picard class of degree one. This
class is $K$-rational as a point of the Picard scheme, whether or
not there is a rational point on the normalization. Its pullback
has degree divisible by $N$. Since a nondegenerate curve in
$\PP^{s-1}$ has degree at least $s-1$, we would have
\[
                \deg M\ge N(s-1)\ge N(r-N)> N+r ,
\]
where $N\ge4$ and $r\ge2N$.

A general hyperplane cuts the embedded smooth open transversely.
The section spans the hyperplane, since two sections with the same
zero divisor are proportional. Thus any $s-1$ points of the section
are independent by the hyperplane monodromy argument above.
Choose $s-2$ of them, with sum $Z$. The resulting pencil
$\mathcal T(-Z)$ generates $M(-Z)$. It has no other base point
by independence, and transversality excludes an additional
multiplicity at a chosen point. Since evaluation on $Z$ is onto
already for $\mathcal T$, it is onto for $H^0(M)$, whence
$h^1(M(-Z))=0$. The pencil therefore gives
$2g-h^0(K_C-M+Z)=2g$ independent products, all zero on $Z$.
Multiplying the full system $\mathcal T$ by one canonical form
nonvanishing on $Z$ gives $s-2$ further independent values there.
Hence
\[
                     r\ge 2g+s-2=N+s>r ,
\]
the final contradiction.
\end{proof}

\section{Relations on the full canonical divisor}\label{sec:intermediate}

Fix a canonical differential and consider all its zeros together.
At each zero we would like to add an evaluation term to $F_p$ so
as to remove the two error terms in the identity for $B_{pq}$.
The obstruction is a decomposable alternating form. We will use
the relations among these forms and their variation in the canonical
linear system.

Throughout this section put $h=g-1$ and $N=2h$.
We work on the geometric generic curve. The constructions also apply
to a general complex fiber, with the passage to the generic point as
in Section~\ref{sec:degrees}. Unless a smaller range is specified,
take $1\leq m\leq 2h-6$. Let $W_0$ be an orthogonal $G_K$-subrepresentation
of dimension $m$. Keep $Q_i,F_p,s,H,B_{pq}$ from
Section~\ref{sec:degrees} for an orthonormal basis of $W_0$.

\subsection{Deleting marked zeros}
Write $P=\PP U$, $D=(\alpha)_0$ for $[\alpha]\in P$, and
$P_{p_1\ldots p_u}=\PP H^0(K_C-\sum p_i)$. For $\alpha=f\,dz$ write
$j(\alpha)=f'(dz)^2$ on $D$. This is independent of coordinates
even at multiple zeros, as the extra term is divisible by $f$.
For $p\in D$ define $\delta_p(\alpha)$ on $D$ by
$(f/z)(dz)^2\bmod f$ at $p$ in a parameter centered there, and zero
elsewhere. It vanishes on $D-p$ and has residue one after division
by $\alpha$. These properties characterize it.

For $A_p=[Np-K_C]$ and $\alpha(p)=0$ we have
\begin{equation}\label{eq:point-reading}
                Q_{A_p}(\alpha)|_D=N\delta_p(\alpha)-j(\alpha).
\end{equation}
Indeed the derivative in the direction moving $p$ pairs to zero
with $\alpha$. Thus the class descends to the unmarked cotangent
space modulo $\alpha U$. At any simple zero $q\ne p$ the Schiffer
calculation of \eqref{eq:twojets} gives $-j_q(\alpha)$, since only
the canonical divisor contributes. For reduced $D$ the remaining
value follows by total residue zero. Both sides extend regularly
over the incidence $\mathcal I=\{(p,[\alpha]):p\in D\}$, a projective
bundle over $C$. Indeed the local division defining $\delta_p$ uses
the ideal of the marked section and the universal divisor is finite
flat over $P$. The identity thus holds for every $D$. One may also
pull it back to any algebraic choice of $p$ after finite base change,
as the velocity of the marked point has zero pairing with $\alpha$.

\begin{lemma}\label{lem:marked-directions}
Fix $u$ general distinct points, $0\leq u\leq h$, and put $S=\sum p_i$.
In $P_{p_1\ldots p_u}$ the directions where the $m+1$ rows
\[
             Q_1(\alpha),\ldots,Q_m(\alpha),j(\alpha)
                        \quad\text{on }D-S
\]
are dependent have dimension at most $m-h$. For one arbitrary
geometric point $p$ with $A_p\notin W_0$ the bound is $m+1-h$.
Subtraction of a marked point removes just one copy.
\end{lemma}
\begin{proof}
A relation on $D-S$ gives on $D$ an equality
\[
           \sum_i c_i Q_i(\alpha)+c_*j(\alpha)
                          =\sum_j b_j\delta_{p_j}(\alpha).
\]
The sum of the $b_j$ is $Nc_*$ by residues, so
\eqref{eq:point-reading} gives a nontrivial relation among the
$Q_i(\alpha)$ and the $Q_{A_{p_j}}(\alpha)$ modulo $\alpha U$.
Indeed the marked rows are holomorphic on this input by
\eqref{eq:marked-taut}, and the inclusion of $H^0(2K_C)$ in
$H^0(2K_C+S)$ preserves the subspace $\alpha U$. Thus the same
relation holds in the marked cotangent space modulo $\alpha U$.
With free markings the $A_{p_j}$ are independent modulo the old
points by moving each mark separately. The marked part of
Corollary~\ref{cor:directions} gives the bound $m-g+1=m-h$.
For a single prescribed algebraic point independent of $W_0$, use
Theorem~\ref{thm:contact} on the unmarked base after finite cover,
with $m+1$ rows. This gives $m+1-h$. The rank conditions on the finite
divisors are algebraic, so the argument applies to any prescribed
point over $\overline K$. In particular this last argument does not
require the marked point to vary freely.
\end{proof}

In particular $A_p\notin W_0$ for all $p$ if $m\le N-2$, since
otherwise $W_0$ contains the span of all its conjugates, contrary to
Theorem~\ref{lem:large-orbit}.

\subsection{Alternating forms at the zeros}
For general $\alpha$ normalize parameters so $j_p(\alpha)=1$ at
every $p\in D$. Set
\begin{equation}\label{eq:diag-data}
\begin{aligned}
 E&=(e_p)_{p\in D},&
 W&=\{(\beta(p))_{p\in D}:\beta\in U\},\\
 v_p&=F_p(\alpha),&
 V&=(v_p)_{p\in D},\qquad L=\ker V,\qquad k=\dim L=N-s .
\end{aligned}
\end{equation}
The $e_p$ and $v_p$ are columns. The rank of $V$ is $s$ by
Corollary~\ref{cor:directions} and the residue calculation of
Section~\ref{sec:degrees}. By the same section every $h$ evaluations
are independent. Thus $W$ has dimension $h$, and every nonzero member
has at least $h+1$ nonzero entries. Taking residues of
$\beta\gamma/\alpha$ gives $W=W^\perp=\ker E$ for the usual dot product.

For $p\ne q$ define $t_{pq}$ by the unique expression
\[
         F_p^t v_q-F_q^t v_p=t_{pq}e_p-t_{qp}e_q .
\]
Set $T=(t_{pq})$ with arbitrary diagonal. On $L$ put
\begin{equation}\label{eq:diag-omega}
 \lambda_p(x)=x_p,\qquad \mu_p(x)=(Tx)_p,\qquad
 \Omega_p=\lambda_p\wedge\mu_p,\qquad
 \Omega(x,y)=(\Omega_p(x,y))_{p\in D}\in W .
\end{equation}
The last inclusion follows by multiplying the preceding identities by
$x_py_q$ and summing, since $Vx=Vy=0$. Adding evaluation terms to
$F_p$ only adds row combinations of $V$ and a diagonal term to row
$p$ of $T$. Changing normalized parameters can also change a sign.
Thus vanishing of $\Omega_p$ is intrinsic. By transitivity of the
monodromy over $P$, at a general divisor either all $\Omega_p$ vanish
or all are nonzero.

\subsection{The equations at a multiple zero}
Write $\rho:\mathcal I\to C$ and $\pi:\mathcal I\to P$ for the two
projections of the universal canonical divisor. Define
\begin{equation}\label{eq:diag-bundles}
\begin{aligned}
  \mathcal Z&=\pi_*(\rho^*K_C^2\otimes\pi^*\OO_P(1)),\\
  \cE&=(H^0(2K_C)\otimes\OO_P(1))/(U\otimes\OO_P),\\
  \mathcal R&=(\cE/\OO_P^m)\oplus\OO_P^{\,m+1-s}.
\end{aligned}
\end{equation}
The map defining $\cE$ is multiplication by $\alpha$. The divisor
sequence gives $0\to\cE\to\mathcal Z\to\OO_P\to0$, with last arrow
the total residue after division by $\alpha$. It is split by
$j(\alpha)/N$. Here $\mathcal R$ is the quotient by the $s$ sections
given by $F$, on the open set where the $Q_i$ are independent in
$\cE$. At a general $[\alpha]$ it identifies with
$\overline K^D/\operatorname{row}(V)=L^\vee$ in the normalized frames.

On $\mathcal I$ there are sections
\begin{equation}\label{eq:diag-section}
 \chi_p=[\delta_p(\alpha)]\in\pi^*\mathcal R,\qquad
 \bar t_p\in(\pi^*\mathcal R/\langle\chi_p\rangle)\otimes\rho^*K_C ,
\end{equation}
the second taken where $\chi_p\ne0$. On a general divisor they
represent $\lambda_p$ and $\mu_p$ modulo $\lambda_p$, respectively.
For the second section restrict to $D-p$, which removes exactly the
span of $\delta_p(\alpha)$ from the values on $D$. Use the expression
\begin{equation}\label{eq:diag-residual}
         B_{pq}(x,\alpha),\qquad e_p(x)=1,\quad e_q(x)=0
                            \qquad(q\in D-p).
\end{equation}
At distinct points this is independent of $x$ and gives $t_{pq}$.
Near the diagonal use the same local parameter for the two variable
points. Every coefficient of $B_{pq}$ is divisible by the parameter
difference. Solving for $x$ with two fixed differentials whose first
jets are independent at $p$ introduces at most a simple pole along
the diagonal. The product thus extends regularly. These formulas
agree on the entire residual divisor by finite flatness over the
marked incidence and agreement over a dense open there.
Changing the lift of $F_p$ by $e_p b_p$ adds
$\langle b_p,F_q(\alpha)\rangle$, which vanishes in the quotient.
The weight at $p$ is one, from the quadratic weight of $F_p$ and
the normalization $e_p(x)=1$. This proves \eqref{eq:diag-section}
also for nonreduced residual divisors.

In what follows assume
\begin{equation}\label{eq:diag-no-point}
                     A_p\notin W_0\quad\text{for every geometric }p .
\end{equation}
This holds throughout our range, as observed above. By
Lemma~\ref{lem:marked-directions} the rank failure on $P$ has
codimension at least $2h-m$, and for each prescribed $p$ the
rank failure after deleting $p$ has codimension at least $2h-m-2$
in $P_p$. In particular the corresponding complements in $P$ and
$\mathcal I$ have codimension at least two.

\begin{lemma}\label{lem:diag-vanish}
Under \eqref{eq:diag-no-point} the $\Omega_p$ cannot all vanish on
a general canonical divisor. For this assertion it suffices that the
two rank failure loci on $P$ and $\mathcal I$ have codimension at
least two.
\end{lemma}
\begin{proof}
If all $\Omega_p$ vanish, $\mu_p$ is proportional to $\lambda_p$
on $L$ since $\lambda_p\ne0$ by the rank assertion after deleting
$p$. By changing $t_{pp}$ we can therefore place the whole $p$-th
row in $\operatorname{row}(V)$. Equivalently,
\[
          B_{pq}(x,\alpha)=\langle b_p,F_q(\alpha)\rangle
                            \quad(q\in D-p)
\]
with $x$ as in \eqref{eq:diag-residual}. These are regular linear
equations on the residual divisor. Where their coefficient matrix
has full column rank, they give a unique regular solution by minors,
since consistency holds generically. The solution has degree zero
in $\alpha$ and extends across the omitted set by normality, in
each coordinate chart at $p$. Every fiber of $\rho$ is projective
and connected, so $b_p$ depends only on $p$.

The corrected maps $F_p-b_pe_p$ now give global quadratic
differentials for every input. Indeed if $e'_p=a e_p$ and
$F'_p=a^2 F_p+u_p e_p$ in a new parameter, the defining equations
on the residual divisor give $b'_p=(a^2b_p+u_p)/a$ by uniqueness. If there is a derivative row, divide
it by its constant leading coefficient and then by a nonzero
input $\beta=f\,dz$. The resulting differential is locally $df/f$
plus a regular differential, contradicting the residue theorem since
its total residue is $N$.

Otherwise write $R_i$ for the corrected rows. For general $D$ we have
$\widetilde B_{pq}(x,\alpha)=0$ for every $x$ and $p,q\in D$,
by the two equations with $p,q$ interchanged and vanishing on
$U_{pq}$. Thus $\sum_i R_i(x)|_D\wedge R_i(\alpha)|_D=0$.
The $R_i(\alpha)|_D$ are independent. Comparing coefficients in a
basis starting with them shows each $R_i(x)|_D$ lies in their span.
For fixed $x$ the induced map $\OO_P(1)\to\cE$ therefore factors
through $\OO_P^m$ on the full rank locus. The factor extends across
codimension two and must vanish. Hence $R_i(x)$ is divisible by
every general $\alpha$, forcing $R_i(x)=0$ for every $x$, a
contradiction.
\end{proof}

\subsection{A line common to all the planes}
We keep the hypothesis $m\le2h-6$. If the planes have a common
line, it varies algebraically with the canonical divisor. We first
determine the possible degrees of this line and show that the
coefficient describing it has no poles on the incidence variety.

\begin{lemma}\label{lem:diag-regular}
Assume \eqref{eq:diag-no-point}, $k\geq4$, and either $g\geq6$ or
$(g,m,s)=(5,2,3)$. Suppose that on a general divisor all $\Omega_p$
are nonzero and a line $\nu$ lies in every plane
$\langle\lambda_p,\mu_p\rangle$. Then $\nu$ is represented by a saturated
map $\OO_P(d_0)\to\mathcal R$ on the full rank locus, with $d_0=0$ or
$1$. There is a section
\[
          b\in H^0(\mathcal I,\rho^*K_C\otimes\pi^*\OO_P(d_0))
\]
such that $\bar t_p=b(p,\alpha)\bar\nu$ modulo $\chi_p$.
For $d_0=0$ it has the form $\beta(p)$ for a fixed $\beta\in U$,
and for $d_0=1$ it has the form $(B\alpha)(p)$ for a fixed linear
map $B:U\to U$. Write $\beta_\alpha$ for $\beta$ or $B\alpha$,
respectively. At a general $[\alpha]$ this differential is nonzero
at all the zeros of $\alpha$, and
\begin{equation}\label{eq:diag-line-products}
                 [\beta_\alpha\gamma]\in\nu_\alpha
                  \quad\text{in }\mathcal R_\alpha\qquad(\gamma\in U).
\end{equation}
\end{lemma}
\begin{proof}
Since the $\lambda_p$ span $L^\vee$, the common line is unique.
It differs from every $\langle\lambda_p\rangle$ on a general divisor,
as otherwise transitivity would put all $\lambda_p$ on that line.
The intersection of the planes is intrinsic. It defines a
rational line in $\mathcal R$, since it descends from the ordering
cover of the zeros. Saturate it in codimension one. On a smooth
variety a line bundle extends over a set of codimension at least two
by taking the closure of a divisor. Hence the map is represented by a
section of $\mathcal R(-d_0)$ with no divisorial zeros on the full
rank locus. The line and the condition that it agree with
$\langle\chi_p\rangle$ are $G_K$-invariant since conjugation acts on the
basis of $W_0$ by orthogonal matrices, and changes of representatives
affect the $t_{pq}$ only by row combinations and diagonal terms.
Since $\lambda_p$ is distinct from the common line, there is a
nonzero rational section $b$ of the indicated bundle satisfying
\begin{equation}\label{eq:diag-scalar}
                          \bar t_p=b(p,\alpha)\bar\nu .
\end{equation}

\smallskip
\noindent\emph{Restrictions to linear systems.}
For $u\leq3$ general marked points, with $u\leq2$ if $g=5$, set
$P_S=P_{p_1\ldots p_u}$ and
\[
             \mathcal R_S=\mathcal R|_{P_S}/
                          \langle\chi_{p_1},\ldots,\chi_{p_u}\rangle .
\]
By Lemma~\ref{lem:marked-directions} these are vector bundles after
removing a set of codimension at least $2h-m-u\geq3$. Indeed a
relation among the marked sections modulo the rows of $F$ would
give a relation among those rows on $D-S$, since the $\delta_{p_i}$
are independent. For every such $S$, including $S=0$, we have
\begin{equation}\label{eq:diag-noquadratic}
                         H^0(\mathcal R_S(-2))=0 .
\end{equation}
To see this, use \eqref{eq:diag-bundles} and successively quotient
by the trivial subbundles. Here $\dim P_S=h-u\geq2$ and
$H^0(\OO(-1))=H^1(\OO(-2))=0$. Removing a closed subset of
codimension at least three preserves these groups by the local
cohomology sequence, since the local rings are regular. This proves
$d_0\leq1$, and any nonzero section of $\mathcal R_S$ can vanish
along a divisor of degree at most one.

For general marked points the image of $\bar t_{p_1}$ in
$\mathcal R_S$ is nonzero. Otherwise on a general $D$ the common
line would lie in the span of each $u$-tuple of the $\lambda_p$.
The intersection of the spans of all $u$-subsets of a basis is zero,
since $k>u$. Here we use that the incidence of ordered distinct
marked zeros dominates the space of general marked points as in
Section~\ref{sec:degrees}. It has finite fibers over $P$ and over
the incidence with just one retained mark. Consequently sets of
codimension at least two in either of those spaces still have
codimension at least two on a general $P_S$, by the dimension
theorem. In particular the representative of $\nu$ has no
divisorial zeros there.

\smallskip
\noindent\emph{Poles dominating the curve.}
Suppose the polar divisor of $b$ has a part dominating $C$. For
general $p$ let $H_p$ be the nonzero effective divisor it cuts on
$P_p$, counting multiplicities. On $P_S$ each of the marked polar
divisors restricts to a divisor of the same positive degree. Indeed
the general such linear space is not contained in its support, by
dominance of the incidence over $\mathcal I$. At a pole of order $e$
for the mark $q$, the image of $\nu$ modulo $\chi_q$ vanishes to
order at least $e$ by \eqref{eq:diag-scalar}. The restricted polar
divisors for different marks have no common component, since the
$\chi_p$ are independent and $\nu$ does not vanish in codimension one.
Thus the image of $\bar t_p$ in $\mathcal R_S$ vanishes along the
polar divisor of each other mark, with at least its multiplicity.
For three marks this contradicts \eqref{eq:diag-noquadratic}.

For $g=5$ use two marks. The same argument shows that $H_p$ is a
single hyperplane in $P_p$, with multiplicity one. Here $m=2$,
$s=3$, and the rows and the two marked sections are independent
everywhere on $P_{pq}$ for general $p,q$. On $H_p$ the representative
of $\nu$ is a regular multiple of $\chi_p$, nonzero generically.
Indeed its zero set in $\mathcal I$ has codimension at least two
since $\pi$ is finite. Thus $d_0\leq0$. The polar degree of $b$
on $P_p$ gives $d_0\geq-1$. If $d_0=0$ the multiple is a nonzero
constant. The two planes $H_p,H_q$ meet in $P=\PP^4$, contradicting
independence of $\chi_p,\chi_q$ there.

If $d_0=-1$, the reciprocal $1/b$ has no poles dominating $C$, since
$b$ has degree $-1$ and polar degree one on a general $P_p$.
For general $\alpha$ the values $b(p,\alpha)$ are all nonzero and
finite, because $\pi$ is finite. In the normalized frames,
\eqref{eq:diag-omega} and \eqref{eq:diag-scalar} give
\begin{equation}\label{eq:diag-wedge}
             \left(\sum_{p\in D}\gamma(p)b(p,\alpha)\lambda_p\right)
                          \wedge\nu=0\qquad(\gamma\in U).
\end{equation}
Indeed this is the pairing of $\Omega$ with the evaluation vector
of $\gamma$ in $W=W^\perp$. Thus $bW$ has dimension $h$ and image
of dimension at most one in $L^\vee$. Since $\operatorname{row}(V)$
has dimension $s=h-1$, it is contained in $bW$. In particular
$j(\alpha)/b$ belongs to the evaluation space of $U$ on $D$,
because the derivative row is present.

A pole of $1/b$ over a point $p$ would occupy the whole fiber $P_p$.
Take a general divisor there, with simple zeros, avoiding the other
finitely many such points. This is possible since the fixed divisor
of $U_p$ is $p$ and the residual system is base point free.
Along a transverse local parameter in $P$ the simple zeros separate
after an \'etale localization. Trivialize the twists from $P$ and
multiply $j(\alpha)/b$ by the parameter to the pole order. Its limit
is nonzero and supported just at $p$. The evaluation spaces have
constant rank $h$ here, and are isotropic by residues in normalized
frames, so they cannot contain such a vector. Thus $1/b$ is regular.

But $H^0(\mathcal I,\rho^*K_C^{-1}\otimes\pi^*\OO_P(1))=0$. By the
divisor sequence on $C\times P$ and Serre duality this is equivalent
to surjectivity of $U\otimes H^0(2K_C)\to H^0(3K_C)$. For a direct
verification, reduce modulo $\alpha H^0(2K_C)$ for a general $\alpha$
and evaluate on $D$. The quadratic differentials give the hyperplane
of vectors with coordinate sum zero. Its products with $W$ span
all coordinates. Indeed a vector orthogonal to every product would multiply
every member of $W$ into a constant vector. Such a multiplier is
zero because the evaluations at any two points are independent.
This rules out the remaining horizontal poles.

\smallskip
\noindent\emph{Poles over individual points.}
On a general $P_p$ the section $b$ is now regular and nonzero, so
$d_0\in\{0,1\}$. A pole over a particular $p$ would give
$\nu|_{P_p}=c_p\chi_p$. The coefficient extends regularly across the
rank failure locus on this fiber by \eqref{eq:diag-no-point} and
Lemma~\ref{lem:marked-directions}. It is a nonzero section of
$\OO_{P_p}(-d_0)$, since $\nu$ does not vanish along a hyperplane.
Hence $d_0=0$ and $c_p$ is a nonzero constant.

This proportionality then holds for all conjugates of $p$. For two
distinct such points $p,q$, compare the two equations on $P_{pq}$
and project to the $\cE/\OO^m$ summand in \eqref{eq:diag-bundles}.
By \eqref{eq:point-reading} the result identifies the lines of the
two additional rows $Q_{A_p},Q_{A_q}$ modulo the original rows,
wherever both are defined. If $A_p,A_q$ were independent modulo
$W_0$, the incidence bound of Theorem~\ref{thm:contact} for $m+2$
rows would bound the dependent directions by $m+2-h<h-2$.
This is impossible on $P_{pq}$ of dimension $h-2$. Thus the
conjugates span a single nonzero line modulo $W_0$. Their full
span then has dimension at most $m+1<N-1$, contradicting
Theorem~\ref{lem:large-orbit}. This proves regularity of $b$.

If $d_0=0$ the projective bundle $\rho$ gives $b=\rho^*\beta$. If
$d_0=1$ use the sequence
\[
  0\to\OO_{C\times P}\to K_C\boxtimes\OO_P(1)
       \to(\rho^*K_C\otimes\pi^*\OO_P(1))|_{\mathcal I}\to0
\]
with the last term understood as pushed forward to the product.
The first map on $H^1$ is the isomorphism
$H^1(\OO_C)\to H^1(K_C)\otimes U^\vee$ of Serre duality.
Thus $b(p,\alpha)=(B\alpha)(p)$ with $B$ unique modulo scalars.
In either case \eqref{eq:diag-wedge}, which applies in every genus,
is precisely \eqref{eq:diag-line-products}. The nonzero section $b$
is nonvanishing on all points of a general $D$ by finiteness of $\pi$.
\end{proof}

\begin{lemma}\label{lem:diag-no-line}
Under \eqref{eq:diag-no-point}, if $k\geq4$ and either $g\geq6$ or
$(g,m,s)=(5,2,3)$, the planes $\langle\lambda_p,\mu_p\rangle$
for a general $D$ with all $\Omega_p\ne0$ have no common line.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:diag-regular}. For fixed $\gamma$ the left side
of \eqref{eq:diag-line-products} is a section of
$\mathcal R(d_0-1)$. Its coefficient relative to the saturated
representative of $\nu$ therefore extends to a section of
$\OO_P(2d_0-1)$, since the representative has no divisorial zeros.
If $d_0=0$ that coefficient is zero. Then the map
$\OO_P(1)\to\cE$ given by $\beta\gamma$ factors through $\OO_P^m$
on the full rank locus and vanishes, as in
Lemma~\ref{lem:diag-vanish}. This is impossible for $\gamma\ne0$.

If $d_0=1$, a section of $\mathcal R(-1)$ is represented by a fixed
$\vartheta\in H^0(2K_C)$ by \eqref{eq:diag-bundles} and
$H^1(\OO_P(-1))=0$, again off a set of codimension at least three.
Write $\ell_\gamma$ for the linear coefficient just obtained.
The difference $(B\alpha)\gamma-\ell_\gamma(\alpha)\vartheta$
in $\cE$ lies in the trivial subbundle of the $Q_i$. Its coefficients
are regular on the full rank locus, so extend to constants on $P$.
By uniqueness at a general point they depend linearly on $\gamma$.
We obtain a linear map $a:U\to\overline K^m$ such that
\[
       (B\alpha)\gamma-\ell_\gamma(\alpha)\vartheta
                 \equiv\sum_i a_i(\gamma)Q_i(\alpha)\pmod{\alpha U}.
\]
This identity of sections of $\cE$ holds for all $\alpha\ne0$,
including the directions of rank failure. For general $\alpha$ the
map $\gamma\mapsto(B\alpha)\gamma\bmod\alpha U$ has rank $h$ by
nonvanishing on $D$, so $\rk a\geq h-1$. At an eigenvector $\alpha_0$
of $B$ the same map is zero. Hence on the image of $a$ the rows at
$\alpha_0$ span at most one dimension. The projective space of
relations there has dimension at least $h-3$. This contradicts
Theorem~\ref{thm:contact}, which bounds the entire incidence including
the projective relation coefficients by $m-h<h-3$.
\end{proof}

\section{Isotropic subbundles and the degree bound}\label{sec:asymptotic}

The alternating forms at the zeros of a canonical differential
can be prescribed as the polar parts of a single matrix. Its graph
defines a maximal isotropic subbundle. We will use the strong
Franchetta theorem twice, first to constrain its slopes and then
to recover a constant maximal isotropic space. A deformation
argument with rank two bundles bounds the dimensions that can occur.

\begin{theorem}\label{thm:asymptotic}
Suppose $g\ge5$ and put
\[
       T_g=\left\lceil\frac52\sqrt g-\frac34\right\rceil ,
                    \qquad N=2g-2 .
\]
Every nonzero finite dimensional $G_K$-stable subspace of
$J(\overline K)\otimes_\Z\C$ has dimension at least $N-T_g$. Thus
\[
                   N+1-T_g\le d_g\le N .
\]
In particular the dimension is at least $g-2$ for $g\ge5$
and at least $g-1$ for $g\ge7$.
\end{theorem}

\subsection{The graph of the polar matrix}
Suppose the dimension bound fails. Choose $W_0$ of least dimension
$m$ among \emph{all} nonzero irreducible subrepresentations of
$J(\overline K)\otimes_\Z\C$. By Theorems~\ref{thm:exterior}
and~\ref{thm:degree} it is orthogonal and $d_g\ge m+1$. Indeed
\[
            1\le m\le N-T_g-1\le 2h-6,\qquad h=g-1 .
\]
Use the notation of \eqref{eq:diag-data}--\eqref{eq:diag-omega}.
We have $s=m$ or $m+1$, so $k=\dim L=N-s\ge T_g$.
Condition~\eqref{eq:diag-no-point} follows from
Theorem~\ref{lem:large-orbit}. By Lemma~\ref{lem:diag-vanish} and
transitivity all $\Omega_p$ are nonzero on a general divisor.

We claim that the planes $\langle\lambda_p,\mu_p\rangle$ have
no common line there. For $g\ge6$ this is Lemma~\ref{lem:diag-no-line}.
In genus five a common line $\langle\nu\rangle$ would give
$\Omega_p=\nu\wedge w_p$. The $\lambda_p$ span $L^\vee$ and
each belongs to $\langle\nu,w_p\rangle$, so the $\Omega_p$ span
$\nu\wedge L^\vee$. This is the image of the dual of
$\bigwedge^2 L\to W$, hence $k-1\le h$. Since $T_5=5$, we obtain
$k=5$, $s=3$ and $m=2$. Lemma~\ref{lem:diag-no-line} applies in
this case as well. The condition of having no common line is open
where the ranks are constant, by taking the kernel of the map to
the sum of the quotients by the planes.

Choose a nonzero differential $\alpha$ over $K$ satisfying these
general conditions, and set $D=(\alpha)_0$. This is possible since
the conditions hold on a nonempty Zariski open and the $K$-points of
$\PP U$ are Zariski dense even after extending scalars. The kernel
$L$ and the map
\[
                \Omega:\bigwedge^2 L\longrightarrow U/\langle\alpha\rangle
\]
are defined over $K$. We justify this descent. The space of functions
on $D$ descends by permuting the zeros. At each zero, take formal
coordinates with $\alpha=z\,dz$. A quadratic differential is then
evaluated relative to $j_p(\alpha)$, independently of the sign of
$z$. Conjugation acts on the rows coming from $W_0$ by an orthogonal
matrix, since the classes \eqref{eq:jet} are algebraic. One can
choose a $K$-linear splitting of the quotient in that formula.
Changing representatives adds a row combination and a diagonal
term to each row of $T$, which does not affect \eqref{eq:diag-omega}.
Thus $L$ descends. Changing the sign of $z$ at $p$ changes the sign
of $\Omega_p$, precisely the change of frame for evaluation of a
one-form. Since the evaluation kernel is $\langle\alpha\rangle$,
the asserted map descends too.

Lift $\Omega$ linearly over $K$ to a map $\omega:\bigwedge^2 L\to U$.
The alternating matrix $R=\omega/\alpha$ is regular off $D$ and at
$p\in D$ has principal part $\Omega_p/z$ of rank two. Equip
$\mathcal V=L\oplus L^\vee$ with its hyperbolic symmetric form,
pairing $x+\lambda$ with $y+\mu$ by $\lambda(y)+\mu(x)$. Let
$\mathcal F$ be the rank $k$ subbundle of $\mathcal V\otimes\OO_C$
obtained by extending the graph of $x\mapsto\iota_x R$ by saturation.
It is maximal isotropic, and $E=\mathcal F^\vee$ fits into
\begin{equation}\label{eq:spin-dual}
       0\longrightarrow\mathcal F\longrightarrow
       \mathcal V\otimes\OO_C\longrightarrow E\longrightarrow0 .
\end{equation}
Every minor of $R$ has poles of order at most two, since the polar
matrix has rank two. At each pole some minor has order exactly two.
The graph's Pl\"ucker coordinates are these minors and the constant
one, so $\det E=\OO_C(2D)$. A global section of $\mathcal F$ is a
constant vector $x+\lambda$. Taking polar parts forces
$\iota_x\Omega_p=0$ for every $p$, hence $x_p=\lambda_p(x)=0$ for
all $p$. Thus $H^0(\mathcal F)=0$ and $\mathcal V\subset H^0(E)$.
At each pole one also has
\begin{equation}\label{eq:spin-vertical}
       \mathcal F_p\cap L^\vee=\im\Omega_p
                               =\langle\lambda_p,\mu_p\rangle .
\end{equation}
In fact the vectors $(zx,z\iota_x R)$ specialize to the indicated
image. The remaining $k-2$ graph vectors obtained from the kernel
of the polar matrix are regular and their projections to $L$
remain independent.

\subsection{A section estimate and the slope filtration}
For a semistable bundle $H$ of rank $r$ and degree $e$ on the
geometric generic curve we will use
\begin{equation}\label{eq:FL}
      h^0(H)<r+\frac{ge^2}{4r(g-1)^2}+\frac{r}{g}
                         \qquad(0\le e\le r(g-1)).
\end{equation}
Feyzbakhsh and Li \cite[Theorem~1.1, (1)]{FL} prove this estimate
on a smooth curve in $|H_X|$ on a complex K3 surface $X$ with
$\operatorname{Pic}(X)=\Z H_X$, $H_X$ ample of square $2g-2$.
Such a surface and a smooth member exist
\cite[Chapter~2, Proposition~3.5, Corollary~3.6 and \S4.2]{Huy}.
The estimate itself has no restriction on $r^2$ relative to $g$.

Here is the specialization argument. A counterexample at the
geometric generic point, with $r,e$ fixed, spreads to a dominant
family with semistable fibers and at least the same number of
sections, by openness and upper semicontinuity. Its image contains
a dense open of the moduli stack. In a smooth chart through the
chosen K3 section take a curve meeting this open and use a discrete
valuation ring on its normalization at that section. After a finite
extension of the fraction field we may choose a counterexample
there. Extend the valuation and apply Langton's semistable
reduction theorem in the relative form of \cite[Theorem~3.1]{Weg}.
The special fiber of the resulting flat family is torsion free
on a smooth curve, hence locally free of the same rank and degree.
The number of sections can only increase. This would contradict
the estimate on the K3 section.

We use two elementary consequences of the strong Franchetta
theorem. For a generated bundle $H$ over $K$ with $H^0(H^\vee)=0$,
the last quotient of its geometric Harder--Narasimhan filtration has
positive degree. In fact a generated bundle of degree zero is trivial,
by taking sections forming a basis at the generic point and using
their determinant. The entire filtration descends to $K$ by
uniqueness. Every graded piece thus has positive degree divisible
by $N$, and its determinant is a power of $K_C$
\cite[Theorem~5.1]{Schroer}. In particular such an $H$ of determinant
$K_C$ is geometrically semistable.

Put $\delta=1-1/g$. We have $\delta k^2\ge4g$. Indeed $T_5=5$,
and for $g\ge6$,
\[
       \frac52-\frac{3}{4\sqrt g}
           \ \ge\ \frac52-\frac{3}{4\sqrt6}
                    \ >\ 2\sqrt{6/5}\ \ge\ 2/\sqrt\delta .
\]
If $E$ were semistable, \eqref{eq:FL} with $e=4(g-1)$ would give
$2k\le h^0(E)<k+4g/k+k/g\le2k$. Since $\det E=K_C^2$, the
filtration must therefore have exactly two pieces
\begin{equation}\label{eq:iso-hn}
 0\longrightarrow A\longrightarrow E\longrightarrow B
           \longrightarrow0,\qquad
      \det A=\det B=K_C,\qquad a=\rk A<b=\rk B .
\end{equation}
Both are geometrically semistable and $a+b=k$. As $b>k/2$,
we have $\delta b^2>g$. Thus \eqref{eq:FL} gives
$h^0(B)<b+g/b+b/g<2b$.

\subsection{Recovering a constant isotropic space}
Set $X=\ker(\mathcal V\to H^0(B))$. Then $\dim X>2a$. The image
of $X\otimes\OO_C\to A$ has positive degree, since otherwise it
would be trivial and have at most $a$ sections. It has degree at
least $N$ by descent to $K$. Semistability of $A$ forces it to have
full rank, and the degree then forces equality with $A$. Write
\[
  0\longrightarrow I\longrightarrow X\otimes\OO_C
             \longrightarrow A\longrightarrow0,\qquad
          t=\rk I=\dim X-a>a .
\]
The dual of $I$ is generated, has determinant $K_C$ and admits no
trivial quotient, since $I\subset\mathcal F$. Hence $I$ is
semistable. The symmetric pairing of $I$ with $X$ vanishes on
$I\times I$, so it induces a map $I\to A^\vee$. This is zero by
the slope inequality $-N/t>-N/a$. The fibers of $I$ span $X$,
as their common annihilator is $H^0(A^\vee)=0$. Thus $X$ is
isotropic.

Dualizing \eqref{eq:iso-hn} inside \eqref{eq:spin-dual} now gives,
fiber by fiber,
\[
       \mathcal F\cap X^\perp=B^\vee,\qquad \mathcal F\cap X=I .
\]
Indeed the pairing $\mathcal F\to X^\vee\otimes\OO_C$ factors
through $A^\vee$ by the dual of evaluation. The subbundle
$B^\vee/I$ of $(X^\perp/X)\otimes\OO_C$ has degree zero and
therefore is constant, by applying the determinant argument to
its dual. Its inverse image in $X^\perp$ is a constant space
$\Lambda$ of dimension $\dim X+b-t=k$. At every geometric $p$ we
have $\Lambda=X+B^\vee_p$. All its vectors consequently give
sections of $E$ taking values in $A$, which means $\Lambda=X$ by
definition of $X$. In particular $X$ is maximal isotropic and
\begin{equation}\label{eq:iso-dual-span}
       0\longrightarrow B^\vee\longrightarrow X\otimes\OO_C
         \longrightarrow A\longrightarrow0,\qquad
           h^0(A)\ge k,\quad h^0(B)\ge k .
\end{equation}
The second bound follows by dualizing, since $H^0(A^\vee)=0$.

If $a=1$, then $X$ contains a hyperplane of every $\mathcal F_p$.
Off $D$, the graph is transverse to $L^\vee$, so
$\dim(X\cap L^\vee)\le1$. At each $p\in D$,
\eqref{eq:spin-vertical} gives a plane in $\mathcal F_p\cap L^\vee$.
The fixed intersection $X\cap L^\vee$ must be a line contained
in every such plane, contradicting the choice of $\alpha$.

\subsection{Varying a system of generators}
Suppose now that $a\ge2$. Applying \eqref{eq:FL} to $A$ gives
\[
                 a+b\le h^0(A)<a+g/a+a/g,\qquad ab<g+a^2/g .
\]
This forces $a^2<g$, since otherwise $a^2+a\ge g+a^2/g$ and
$b\ge a+1$. Integrality gives $ab\le g$. Hence $g\ge6$,
$b\le g/2$ and, by $(a-2)(b-2)\ge0$, $k\le g/2+2$. In particular
\begin{equation}\label{eq:iso-minimum}
        d_g\ge m+1,\qquad m\ge N-1-k\ge 3g/2-5>g/2\ge b .
\end{equation}
Here it was essential to choose $m$ minimal at the outset.

Every geometrically semistable bundle over $K$ of determinant
$K_C$ and rank $r\le b$ is now geometrically stable. Otherwise
take a geometric Jordan--H\"older factor of rank $0<c<r$ and
determinant $M$. Its class has at most $r$ conjugates, since the
multiset of factors is intrinsic. The point $M^r\otimes K_C^{-c}$
of $J$ must be zero by \eqref{eq:iso-minimum}. For any conjugate
$M'$ the class $M'\otimes M^{-1}$ is thus torsion of degree of
definition at most $r^2<2^{2g}-1$. By Lemma~\ref{lem:univ-torsion}
it vanishes. This gives a $K$-point of the Picard scheme of degree
$cN/r$ strictly between $0$ and $N$, contrary to strong Franchetta.

Put $u=b+2$ and take a general $K$-subspace $R\subset H^0(B)$
of dimension $u$. Such a space exists by \eqref{eq:iso-dual-span}.
It generates $B$, since failure at a fixed point imposes at least
three conditions when possible. Put $W=R^\vee$ and dualize the
evaluation sequence to obtain
\begin{equation}\label{eq:iso-rank-two}
      0\longrightarrow B^\vee\longrightarrow W\otimes\OO_C
                       \longrightarrow Q\longrightarrow0 .
\end{equation}
The bundle $Q$ has rank two and determinant $K_C$. It is generated
and $H^0(Q^\vee)=0$, so it is geometrically semistable by the slope
argument above. Both $Q$ and $B$ are therefore geometrically stable.
Also $W\subset H^0(Q)$ since $H^0(B^\vee)=0$.

We claim that
\begin{equation}\label{eq:iso-grass}
        (a-2)(b+2)\le u(h^0(B)-u)
                     \le 3g-3-\frac{u(u+1)}2 .
\end{equation}
Only the second inequality needs proof. Work over $\overline K$
and put $l=h^0(Q)$. Vary $R$ on the open set of the Grassmannian
where it generates $B$. The resulting variation of $Q$ has
Kodaira--Spencer map
\[
    \kappa:\Hom(R,H^0(B)/R)\longrightarrow H^1(\End_0 Q).
\]
The determinant is fixed on the curve, hence the trace is zero.
The target has dimension $3g-3$ by stability and Riemann--Roch.
The sections in $W$ lift in every tangent direction, so each class
in the image has zero cup product with each of these sections.
Under Serre duality it therefore annihilates the products of $W$
with $H^0(Q)$ in $H^0(\Sym^2 Q)$. Indeed $Q^\vee\otimes K_C=Q$,
and the projection in $Q\otimes Q$ dual to the trace free part
is symmetrization. By Teixidor's canonical Petri theorem
\cite[Theorem~1.1]{Teixidor}, the map
$\Sym^2 H^0(Q)\to H^0(\Sym^2 Q)$ is injective. The products thus
have dimension $ul-u(u-1)/2$.

We show that the kernel of $\kappa$ injects into $\Hom(W,H^0(Q)/W)$.
Write $i,q$ for the arrows into and out of $W\otimes\OO_C$ in
\eqref{eq:iso-rank-two}. Lift a tangent vector to a map
$R\to H^0(B)$ and transpose the resulting evaluation map to get
$j:B^\vee\to W\otimes\OO_C$. Over the dual numbers the inclusion
deforms to $i+\epsilon j$. The deformation class of the quotient
is, up to sign, the connecting image of $qj$ on applying
$\Hom(-,Q)$ to \eqref{eq:iso-rank-two}. Indeed a trivialization
of the quotient reducing to the identity is given by a surjection
$q-\epsilon T$ killing $i+\epsilon j$, or equivalently by a map
$T:W\to H^0(Q)$ with $Ti=qj$.

For a vector in the kernel such a $T$ exists, unique modulo
scalar multiples of $q$ by stability of $Q$. Changing the lift
adds $Di$ to $j$ and $qD$ to $T$ for some $D\in\End(W)$. Thus
$T$ modulo $W$ gives a well-defined linear map on the kernel.
If $T=qD$, then $j-Di$ factors through $i$ by an endomorphism of
$B^\vee$, necessarily scalar by stability of $B$. It follows that
the original tangent vector is zero. Adding the kernel bound
$u(l-u)$ to the image bound $3g-3-ul+u(u-1)/2$ proves
\eqref{eq:iso-grass}.

\subsection{The numerical contradiction}
Expanding \eqref{eq:iso-grass} and using $k\ge T_g$ gives
\[
       k^2+k+4-a^2+3a\le6g,\qquad g\le\frac{(4k+3)^2}{100}.
\]
In fact $5a\le k+2$. Otherwise $a\ge(k+3)/5$ by integrality and,
since $a<k/2$ and $k\ge5$,
\[
        ab=a(k-a)\ge\frac{(k+3)(4k-3)}{25}
                         >\frac{(4k+3)^2}{100}\ge g ,
\]
contrary to $ab\le g$. The function $-a^2+3a$ decreases for
$a\ge2$, so
\[
       6g\ge\frac{24k^2+36k+126}{25}
                              >6\,\frac{(4k+3)^2}{100}\ge6g .
\]
This proves the dimension bound. Theorem~\ref{thm:degree} gives
the asserted interval for $d_g$. Finally $T_5=5$, $T_6=6$ and
$T_g\le g-1$ for $g\ge7$, proving the remaining assertions of
Theorem~\ref{thm:asymptotic}.

\begin{corollary}\label{cor:twotransitive}
For $g\ge7$ the action of $G_K$ on the zeros of every nonzero
canonical differential defined over $K$ is doubly transitive.
\end{corollary}
\begin{proof}
The zero divisor is one reduced orbit of size $N$, as in the proof of
Theorem~\ref{thm:degree}. The map from its complex permutation module
to $V$ sending $p$ to $A_p$ has kernel the constants by
Theorem~\ref{lem:large-orbit}. Thus the augmentation subspace,
of dimension $2g-3$, embeds in $V$. Every irreducible constituent
has dimension at least $g-1$ by Theorem~\ref{thm:asymptotic}.
The augmentation subspace is therefore irreducible. The commuting
algebra of the permutation module has dimension two. Its basis of
orbit matrices shows that there are just two orbits on ordered
pairs, as claimed.
\end{proof}

\section{The least degree after adding marks}\label{sec:markedend}

We combine the unmarked bounds with the comparison of
Theorem~\ref{thm:marked-transfer}. Return to $F=\C(\mathcal M_{g,n})$
and to the notation of Section~\ref{sec:marked}.

\begin{corollary}\label{cor:marked-degree}
Let $g\geq5$ and $n\geq0$. Every nontrivial irreducible
$G_F$-subrepresentation of $J(\overline F)\otimes_{\Z}\C$ has
dimension at least $g-2$. For any extension $L/F$ of degree at
most $g-2$ one has
\begin{equation}\label{eq:marked-degree-group}
 J(L)=J(F)=
 \left\{\sum_{i=1}^n a_i p_i-bK_C\ \middle|\
      a_i,b\in\Z,\quad\sum_{i=1}^n a_i=(2g-2)b\right\}.
\end{equation}
The same conclusion holds for a possibly infinite Galois extension
$L/F$ if every irreducible complex representation of every finite
quotient of $\Gal(L/F)$ has dimension at most $g-3$.
In particular it holds for the compositum of $F^{\ab}$ with any
generalized dihedral Galois extension of $F$.
\end{corollary}

\begin{proof}
The representation bound follows from Theorems~\ref{thm:asymptotic}
and~\ref{thm:marked-transfer}. For a point over an extension of
degree $d\leq g-2$, the span of its conjugates after tensoring
with $\C$ is a quotient of a transitive permutation representation
of degree at most $d$. Every nontrivial constituent has dimension
at most $d-1$. Thus any two conjugates differ by torsion. The
difference is defined over an extension of degree at most $d^2$.
By regularity the Galois image on $J[\ell]$ for each prime $\ell$
is still the full symplectic group. A nonzero point of order $\ell$
has $\ell^{2g}-1>d^2$ conjugates. Taking a suitable multiple of a
nonzero torsion difference would contradict this bound.

In the Galois case each orbit factors through a finite quotient, so
again every difference of conjugates is torsion. If $L$ contains a
nonzero point of order $\ell$, normality puts all of $J[\ell]$ in
$J(L)$. The resulting symplectic quotient acts transitively on its
$\ell^{2g}-1$ nonzero vectors. A vector stabilizer has at most
$2\ell$ orbits there, since the multiples are fixed and the other
vectors are classified by their pairing with the fixed vector, by
extension of symplectic isometries. The sum of squares of the
multiplicities in the permutation representation is therefore at
most $2\ell$, by counting orbits on ordered pairs. If all constituent
dimensions were at most $g-3$, the permutation representation would
have dimension at most $2\ell(g-3)<\ell^{2g}-1$. This excludes
torsion and proves descent. The formula for $J(F)$ follows from
\cite[Theorem~5.1]{Schroer}.

Finally, the Galois group of the indicated compositum embeds in a
product of an abelian group and a group with an abelian subgroup of
index at most two. It too has an abelian subgroup of index at most
two, as does every finite quotient. An eigenvector for that subgroup
in any irreducible representation has at most two translates up to
scaling, so the dimension is at most two.
\end{proof}

\begin{corollary}\label{cor:marked-sharp}
For every $g\geq5$ and $n\geq1$, the least degree of an extension
of $F$ giving a new point on $J$ is $g-1$. The least dimension of a
nontrivial irreducible constituent of $J(\overline F)\otimes_{\Z}\C$
is $g-2$. Both minima are attained by the residual zeros of the
canonical differential vanishing to order $g-1$ at $p_1$.
\end{corollary}

\begin{proof}
Since $p_1$ is general, its canonical vanishing sequence is
$0,1,\ldots,g-1$. The unique projective differential vanishing to
order $g-1$ there is defined over $F$ and has divisor
\[
                         (g-1)p_1+E,\qquad \deg E=g-1 .
\]
The residual divisor misses $p_1$ and all the other marks, which
are general independently of $p_1$. Take a geometric point $q$ of
$E$. If $q$ were rational over $F$, the system $H^0(K_C-q)$
would have base divisor $q$ by the canonical embedding, contradicting
Lemma~\ref{lem:marked-bases}. The Abel map based at $p_1$ is an
embedding, so $[q-p_1]$ is a new point with field of definition
$F(q)$. Corollary~\ref{cor:marked-degree} now gives
$[F(q):F]=g-1$. In particular $E$ consists of one reduced orbit.

For two distinct conjugates $q,q'$ the difference $[q-q']$ is
nonzero and has degree at most $(g-1)^2<2^{2g}-1$, so it has
infinite order. The map from the permutation module of the orbit
sending $q$ to $[q-p_1]$ therefore has nonzero image on the
augmentation subspace. This subspace has dimension $g-2$ and no
invariant vector. The representation bound in
Corollary~\ref{cor:marked-degree} forces it to map isomorphically
onto an irreducible subrepresentation. In particular the Galois
group acts doubly transitively on the residual zeros, since its
permutation module has endomorphism algebra of dimension two.
\end{proof}

\begin{remark}
The stronger assertion that the residual permutation group is the
full symmetric group also follows from the known monodromy of
labeled zeros \cite[Lemma~7.3]{CalderonSalter}. For $n=1$, over the
open set just used, the differentials form the complement of the
zero section in a line bundle on $\mathcal M_{g,1}$. This is an
open set of the stratum with multiplicities $(g-1,1^{g-1})$, since
the unique multiple zero recovers the mark. The labeled stratum is
a smooth orbifold. Its connected component over the component in
question is irreducible by the cited monodromy result. Thus the cover
ordering all the simple zeros stays connected on this nonempty open
set. It follows that the ordering cover over the marked
base is connected as well. Adding further free marks preserves
the Galois group by regularity.
\end{remark}

\end{document}